\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{booktabs,tabularx,enumitem,xcolor,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,52,80}
\definecolor{sea}{RGB}{0,94,88}
\definecolor{clay}{RGB}{140,63,28}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{
 pdftitle={Hyperbolic Embeddings for Tensor Isomorphism},
 pdfauthor={David Ganz},
 pdfsubject={Symplectic equivalence, degeneration depth and orbit equations},
 pdfkeywords={tensor isomorphism, symplectic groups, orbit closures, degenerations, polynomial calculus}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sp}{Sp}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\allowdisplaybreaks[2]
\setlist{itemsep=3pt,topsep=5pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Hyperbolic Embeddings\\[3pt]for Tensor Isomorphism\par}
\medskip
{\large\color{sea}Symplectic equivalence, degeneration depth and orbit equations\par}
\bigskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}

\begin{abstract}
Over every field, ordinary three-tensor isomorphism and
three-tensor isomorphism under independent symplectic groups
are polynomial-time equivalent in the field-arithmetic model. The reduction to the symplectic
problem doubles each side and fills the new coordinates with zeros.
In characteristic different from two we characterize when a
simultaneous stabilizer of forms, flags and operators contains extensions
of every basis change on some subspace of prescribed dimension
at least two.

For mixed tensors with shared vector and covector slots, hyperbolic
doubling preserves the minimum pole bound of a degeneration over
the original Laurent series field. We describe the transporter
schemes, count their points over finite local rings and determine
which symplectic transporters lift to first and second order in a
family of bilinear forms in characteristic two.

Over algebraically closed fields, a single symplectic orbit closure
per size inside the nullcone realizes every affine scheme of finite
type as an affine-linear section. Its least set-theoretic
defining degree is $\exp(\Theta(r^2))$ in format $(2r)^3$. We give
an exact tangent-space formula in all characteristics and generators
of the ideal in characteristic zero. We also obtain degree bounds for
algebraic refutations and a quadratic lower bound on the number of
continuity pieces needed to reduce tensor isomorphism to compact
group actions.
\end{abstract}


\clearpage
\begingroup
\fontsize{10.45}{11.8}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Let \(T\in V_1\otimes V_2\otimes V_3\). Give each \(V_i\) a
second copy of the same dimension, interpreted as the dual
space, and set every new entry of \(T\) equal to zero. In the
doubled space there is a natural alternating form. A change of
basis on the original coordinates can be compensated for by its
inverse transpose on the new coordinates. The resulting change of
basis preserves the form. The difficulty goes in the other
direction. A symplectic matrix can interchange the original and
new coordinates. Why should an isomorphism of the enlarged tensors
imply an isomorphism of the original ones?

A small example captures the issue. If the first mode of \(T\)
has dimension ten and its flattening has rank three, the tensor
sees only a three-dimensional subspace of that mode. An ambient
isomorphism need not identify two prescribed ten-dimensional
subspaces. It must identify the two three-dimensional images of
the flattenings. Over a field we can extend that identification
to the original ten-dimensional spaces. The same reasoning in all
three modes gives an ordinary isomorphism.

This observation gives the missing reduction in the symplectic part of a question of
Chen, Grochow, Qiao, Tang and Zhang~\cite[Question~1.8]{CGQTZ}.
It also suggests a question about the information retained by
the embedding. The answer depends strongly on the comparison
one makes. Exact isomorphism survives. Membership of one tensor
in the orbit closure of another survives, even with a prescribed
bound on poles in each mode. Yet every pair of enlarged tensors
in this example has intersecting orbit closures.

\subsection{Three comparisons}

We use the orbit problem defining the class \(\mathsf{TI}\)
of Grochow and Qiao~\cite{GQ}. The inputs are two three-tensors
of matching format over the same field. The changes of basis in
their three ordered positions are independent. Following
\cite{CGQTZ}, we write \(\mathsf{TI}_{\mathrm{Sp}}\) for the
corresponding reduction class with symplectic changes of basis.
Both are classes under polynomial-time many-one reductions.
Statements over a general field use exact field arithmetic and
dense coordinates. Over a fixed finite field the constructions
also have polynomial bit cost.

For a group \(G\) acting on a vector space, let \(Gx\) denote
the orbit of \(x\). In the geometric statements take the field
algebraically closed and closures in the Zariski topology. Consider
the following three questions.
\begin{enumerate}[leftmargin=2.4em,label=\textup{(\roman*)}]
\item Does \(y\) belong to \(Gx\)?
\item Does \(y\) belong to \(\overline{Gx}\)?
\item Do \(\overline{Gx}\) and \(\overline{Gy}\) intersect?
\end{enumerate}
For the second question the order of the two inputs matters.
The third is the comparison studied for tensor actions by Lysikov
and Walter~\cite{LW}. For reductive groups it is closely connected
with equality of polynomial invariants. The second can ask for
equations of one specific orbit closure, a problem studied for
tensor varieties in~\cite{BILPS}.

Write
\[
 H(V)=V\oplus V^*,\quad
 \omega((v,\alpha),(w,\beta))=\beta(v)-\alpha(w),\quad
 j(v)=(v,0).
\]
We also use \(j\) for the induced embedding on tensors. For pure
primal inputs, the one-parameter subgroup acting as \(tI\) on the
first half and \(t^{-1}I\) on the second half in one mode multiplies
the embedded tensor by \(t\). Its limit is zero. In particular
\(0\) and a nonzero padded pure tensor have intersecting closures,
and the latter can degenerate to the former but not conversely.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
 box/.style={draw=ink!65,fill=ink!4,rounded corners=2pt,
 inner xsep=6pt,inner ysep=7pt,text=ink},
 lab/.style={text=ink,fill=white,inner sep=2pt}]
\node[box] (x) at (0,2.35) {ordinary orbit of \(x\)};
\node[box] (y) at (7.1,2.35) {ordinary orbit of \(y\)};
\node[box] (jx) at (0,0) {symplectic orbit of \(j(x)\)};
\node[box] (jy) at (7.1,0) {symplectic orbit of \(j(y)\)};
\node[draw=clay,fill=clay!5,circle,inner sep=3pt] (z) at (3.55,-1.65) {\(0\)};
\draw[->,very thick,sea] (x) -- node[lab,above]{degeneration} (y);
\draw[->,very thick,sea] (jx) -- node[lab,above]{degeneration} (jy);
\draw[->,ink] (x) -- node[lab,right]{padding} (jx);
\draw[->,ink] (y) -- node[lab,left]{padding} (jy);
\draw[->,dashed,clay,thick] (jx) -- (z);
\draw[->,dashed,clay,thick] (jy) -- (z);
\end{tikzpicture}
\caption{For independent ordinary modes the horizontal arrows
exist together. Both dashed arrows exist even if neither horizontal
arrow exists. The diagram concerns pure tensors.}
\label{fig:comparison}
\end{figure}

\subsection{Extending the action and recovering the witnesses}

Theorem~\ref{fm:symplectic} gives
\(\mathsf{TI}_{\mathrm{Sp}}=\mathsf{TI}\) in every characteristic.
Chen, Grochow, Qiao, Tang and Zhang already proved
\(\mathsf{TI}_{\mathrm{Sp}}\subseteq\mathsf{TI}\)
\cite[Theorem~1.4]{CGQTZ}, using the tensor-system construction
of Futorny, Grochow and Sergeichuk~\cite{FGS}. The reduction into
the symplectic problem uses the literal zero extension described
above. Its output has eight times as many entries in order three.
This size statement applies to that direction. The opposite
direction uses a polynomial-size system reduction. Quantitative
comparisons of side lengths among the ordinary tensor problems are
developed in~\cite{GQIV}.

There are two ways to vary the group. One can impose further
labelled constraints while looking for a subspace on which all
basis changes still extend. Or one can insist on the same basis
change in several positions of a tensor, possibly acting dually in
some of them. For the first variation, Section~\ref{sec:structure}
packs any number of labelled forms, subspaces and operators on a
fixed collection of spaces into a bounded number of tensors.
In characteristic different from two, Theorem~\ref{fm:criterion}
recognizes the existence of an extendible \(n\)-plane for \(n\ge2\)
by a pair of matrix algebras interchanged by an involution. An
individual extension for every element of \(\GL_n\) then gives an
algebraic choice of extensions on that very plane. This treats a
part of the general form-preserving problem posed in
\cite[Question~1.11]{CGQTZ}.

For the second variation, a \emph{mixed record} is a labelled list
of tensors in words in named spaces and their duals. A name carries
one matrix \(g\) in all vector positions and \(g^{-T}\) in all
covector positions. The two kinds of positions go into opposite
halves of \(H(V)\). The relation between their supports is now a
pairing which must survive recovery. In addition to the alternating
form we consider the split quadratic form \(q(v,\alpha)=\alpha(v)\).
In characteristic two the polar form of \(q\) is alternating.
An isometry of that polar form need not preserve \(q\).

A \emph{transporter} is a tuple of allowed maps taking one record
to the other. Its polynomial equations with invertibility imposed
define the transporter scheme. Section~\ref{sec:transport} proves
the following statements.
\begin{itemize}[leftmargin=1.6em]
\item For finite free modules over a commutative semilocal ring,
an arbitrary padded transporter agrees on the occupied slots with
the lift of an ordinary one. We exhibit a ring on which global
recovery fails even though all local comparisons succeed.
\item Over a general ring the scheme of padded transporters is
locally a product over a space of complementary halves.
The fibers are ordinary transporter schemes. The space of halves
gives the precise correction to the number of transporters,
including the contribution of torsion over a finite local ring.
\item In characteristic two the forms with matrix
\(\left(\begin{smallmatrix}0&I\\(1+t)I&0\end{smallmatrix}\right)\)
encode three groups at one parameter value. The special fiber
allows symplectic transporters. Lifting modulo \(t^2\) requires
exactly quadratic transporters. Lifting modulo \(t^3\) requires
exactly block lifts of ordinary transporters.
\end{itemize}
The last statement follows from a description of the entire
family as a union of schemes in Theorem~\ref{tr:flag}.

\subsection{Directional degeneration and its cost}

A Laurent witness is a change of basis over \(k((t))\) for which
the transformed record has no poles and specializes to the target.
The change of basis itself and its inverse can have poles.
Theorem~\ref{thm:depth} allows any bound on the maximum of these
two pole orders, separately for each name. Exactly the same vectors
of bounds work before and after hyperbolic doubling, even when the
ground field is finite. Corollary~\ref{cor:direction} gives the
consequence for closures over an algebraically closed field.

There is a reason to distinguish this assertion from the comparison
of two groups on an unchanged representation space. In the theory
of symmetric quivers, Boos and Cerulli Irelli identify settings
where the ordinary degeneration order induces the symmetric
one~\cite{BoosI}, and exhibit a failure for a quiver with
relations~\cite{BoosII}. Here we change the representation
and keep track of the two prescribed halves at the endpoints.
In the interior of the family these halves move. On reduction
they can cease to be complementary. The proof takes the pairing
between the two moving lattices, filters the common special
subspace by the orders of contact and divides the elementary
divisors between two maps. Keeping both maps integral yields
inequalities for the valuations of all minors.

\subsection{Geometry inside the nullcone}

For pure tensors an ordinary orbit closure \(X\) has a simple
relation to the closure \(Y\) of its image under the larger group.
Primal projection maps \(Y\) into \(X\). Together with inclusion
this gives two maps whose composite on \(X\) is the identity.
Thus every equation of \(X\) extends, every affine-linear section
pulls back with its full ideal, and the graded relations measured
by Koszul homology split off those of \(Y\).

There are related questions for ordinary subspace varieties,
where one restricts the dimensions of the individual supports
\cite[Theorem~3.1]{LandWey}, and for classical determinantal
varieties with isotropic image~\cite{SamW}. For the symplectic
group the columns of one flattening alone give a natural
representation on a list of vectors. Its nullcone is studied
in~\cite{PTW}. Our problem imposes these conditions simultaneously
on several flattenings of the same tensor and allows arbitrary
additional equations from a stable variety \(X\).

In characteristic zero Theorem~\ref{geo:ideal} gives generators
of the entire ideal of \(Y\). In all characteristics
Theorem~\ref{geo:tangent} determines the tangent space along
every stratum of support ranks. For instance, at a smooth
ordinary point a drop of two from the generic support dimension
in a symplectic mode forces a singularity after padding. One
lost dimension suffices in a split quadratic mode. An explicit
family realizes both thresholds.

As an application, let \(e_1,\ldots,e_r\) be the standard basis
of a primal half in each of three spaces of dimension \(2r\).
Consider the closure of the orbit of
\[
                  \sum_{a=1}^r e_a\otimes e_a\otimes e_a
\]
under the product of three symplectic groups. Every positive-degree
homogeneous invariant vanishes everywhere on it. Yet its least
set-theoretic defining degree is \(\exp(\Theta(r^2))\).
For a list of polynomials represented by a division-free arithmetic
circuit of size \(s\), an affine-linear section of a member with
\(r=O(s+1)\) realizes the ideal of the list exactly. The same
conclusions hold for one symplectic group on a space of dimension
\(6r\) acting simultaneously on the three slots of an ordered
tensor. These transfers in Theorem~\ref{geo:universal} use the
degree and scheme results for ordinary five-slice border rank
from~\cite{FiveSlices}.

\subsection{Certificates and continuity}

The last two sections ask what properties a reduction can preserve
beyond its decision answer. Section~\ref{sec:cert} constructs
polynomial recovery maps of degree at most three from the padded
matrices and their named inverses, assuming matching support
dimensions and pairing ranks. This gives an explicit comparison
of Polynomial Calculus degrees. In the opposite direction no
matching condition is needed, and a substitution transfers
sparse lower bounds as well. We apply it to the single-slice
examples of~\cite{RankOne}.

Section~\ref{sec:boundary} considers single-object maps to actions
with Hausdorff orbit spaces, including definite orthogonal and
unitary actions. A map which preserves and reflects real tensor
isomorphism needs at least \(1+n(n+1)/2\) pieces of continuity
on \(n\times n\times2\) pencils, even inside the special-linear
nullcone. A quadratic bound persists on concise cubic tensors
with a fixed slice determinant. The argument counts distinct
orbits along a degeneration chain. It places no restriction on
a general decision reduction that can use both inputs jointly.

\section{Extending a change of basis on a subspace}\label{sec:structure}

A tensor supported on a proper subspace can have transporters that move the
rest of the ambient space quite freely. This is useful when the group of
allowed transformations is small. We can prescribe its action on the
subspace carrying the data and use the rest of the space to satisfy the
constraints defining the group. The issue in recovering an ordinary
transporter is that the image of the prescribed subspace need not be
prescribed. The tensor itself determines a smaller subspace whose image
\emph{is} prescribed.

We work over a field $k$ with finite-dimensional spaces. Ordinary tensor
isomorphism compares elements of $V_1\otimes V_2\otimes V_3$ under the
product of the three general linear groups. A named space in a list of
tensors carries one change of basis across all its occurrences. On dual
occurrences the change is the inverse transpose. A subscript on
$\mathsf{TI}$ specifies the allowed groups in the orbit problem generating
the reduction class, following \cite[Section~1.5]{CGQTZ}. The reductions
below use dense coordinates and exact field operations. For a fixed finite
field they have polynomial bit cost. Whenever a family depends on the
format, our complexity assertions require the displayed auxiliary data,
including the embeddings, to be constructible in polynomial time and of
polynomial size.

\subsection{What an ambient transporter must preserve}

For $T\in\bigotimes_{a=1}^d V_{i_a}$, write $S_a(T)\subset V_{i_a}$
for the image of the contraction map
\[
    \bigotimes_{b\ne a} V_{i_b}^* \longrightarrow V_{i_a}.
\]
In particular $S_a(0)=0$. In bases extending bases of these spaces,
a coefficient with any index outside the corresponding support vanishes,
as one sees by contracting against the dual basis vectors in all the
other slots. Thus $T$ belongs to $\bigotimes_a S_a(T)$. The support in
slot $a$ transforms by the map in that slot under a product of
isomorphisms. This follows by moving all other changes of basis to the
domain of the contraction map. Under a product of injections the support
still maps onto the new support, since the duals of the other injections
are surjective.

\begin{proposition}\label{fm:extension}
For each name $i$ let $j_i:V_i\hookrightarrow W_i$ be an injection and
let $G_i\leq\GL(W_i)$. Suppose that for every $g\in\GL(V_i)$ some
$h\in G_i$ satisfies $h j_i=j_i g$. Applying the injections to every
slot preserves and reflects simultaneous isomorphism of any finite list
of tensors with primal slots, including repeated names.
\end{proposition}

\begin{proof}
Use the given extensions for the forward implication. For the reverse
implication, let $L_i$ be the sum of all the supports with name $i$
over the source list and let $L_i'$ be the corresponding target sum.
An ambient transporter $(h_i)_i$ takes $j_i(L_i)$ onto $j_i(L_i')$.
Consequently it determines an isomorphism $L_i\to L_i'$ inside $V_i$.
Complete bases on both sides to extend this map to $g_i\in\GL(V_i)$.
The transformations $h_i j_i$ and $j_i g_i$ agree on every support
where the name occurs. They therefore act identically on each source
tensor. Injectivity of the tensor product of the $j_i$ gives the result.
\end{proof}

The construction is linear in the input coordinates. In particular it
works when the mode supports have different dimensions in different
modes. The conclusion about simultaneous isomorphism concerns any
finite list, whereas the complexity of converting a list back to one
ordinary tensor requires a size bound. We give such a bound next.

\subsection{Encoding arbitrarily many labelled constraints}

We use the tensor-system theorem of Futorny, Grochow and Sergeichuk
\cite[Theorem~1.1]{FGS} in the quantitative formulation of
\cite[Theorem~4.1 and Appendix~B]{CGQTZ}. It reduces a system of
tensors of orders at most three with specified primal and dual slots
to one ordinary three-tensor. The dimension bound is polynomial in
the total dimension of the named spaces for a fixed number of tensors.
Its dependence on the number of tensors makes it important to control
that number before applying the theorem.

\begin{proposition}\label{fm:labels}
Fix the number of named spaces and the signatures of a fixed list of
input tensors of orders at most three. On each space $W$ allow the
simultaneous stabilizer of labelled bilinear forms and labelled
subspaces, intersected with the centralizer of labelled endomorphisms.
The numbers of labels can grow with the input. For explicitly given
data this orbit problem reduces in polynomial time to ordinary tensor
isomorphism over the same field.
\end{proposition}

\begin{proof}
At a space $W$, pad the three lists with zero objects to a common
length $r\geq 1$. Introduce a new space $L$ with basis $e_1,\ldots,e_r$,
a distinguished vector $e_1$ and the operator $N$ with
$Ne_i=e_{i+1}$ for $i<r$ and $Ne_r=0$. Regard the operator as an
element of $L\otimes L^*$. A comparison of the two labelled systems
must fix $e_1$ and commute with $N$. It then fixes the entire basis
of $L$. This step uses only two auxiliary tensors, even over a field
with fewer than $r$ elements.

Write $B_i$ for the forms and $A_i$ for the endomorphisms. Include
the two tensors
\[
  \sum_{i=1}^r B_i\otimes e_i\ \in W^*\otimes W^*\otimes L,
  \qquad
  \sum_{i=1}^r A_i\otimes e_i\ \in W\otimes W^*\otimes L .
\]
Since the labels are fixed pointwise, a map $h$ on $W$ stabilizes these
two tensors precisely when $B_i(hu,hv)=B_i(u,v)$ and $hA_i=A_i h$
for all $i$. Neither nondegeneracy nor a symmetry condition on $B_i$
enters here.

For the subspaces $U_i$ choose a single auxiliary space $D$ and an
injection
\[
    F:D\longrightarrow W\otimes L,\qquad
    \im F=\bigoplus_{i=1}^r U_i\otimes k e_i .
\]
Omit this tensor when the image is zero. Otherwise it has order three,
with $D$ in a dual slot. There is an invertible $d$ on $D$ satisfying
$(h\otimes 1)F=Fd$ precisely when $h$ stabilizes every $U_i$.
Indeed preservation of the image can be tested independently in
each label coordinate. When the image is preserved, restricting
$h\otimes 1$ to it determines $d$ uniquely. No relation among chosen
bases for different $U_i$ has been imposed.

This introduces at most five tensors per named space. Their dimensions
are polynomially bounded since $\dim D\leq r\dim W$. The fixed-system
theorem now applies. The same construction compares two different
lists of constraints with corresponding labels, after rejecting
dimension mismatches of corresponding subspaces.
\end{proof}

In particular a complete flag, a family of intersecting subspaces, or a
pencil with many separately prescribed coefficients causes no increase
in the number of tensors needed by the last step. The group in the
proposition is the full group defined by the displayed data. A proper
subgroup preserving the same data may require additional constraints.

\subsection{Classical groups and the five actions}

Equip $H(V)=V\oplus V^*$ with the form
\[
 \omega((v,\alpha),(w,\beta))=\beta(v)-\alpha(w).
\]
It is alternating and nondegenerate in every characteristic. Let
$j(v)=(v,0)$. For $g\in\GL(V)$ put
\[
    \widehat g=\diag(g,g^{-T}).
\]
The equality $(g^{-T}\beta)(gv)=\beta(v)$ gives
$\widehat g\in\Sp(H(V))$ and $\widehat g j=jg$.

\begin{theorem}\label{fm:symplectic}
Over every field, $\mathsf{TI}_{\mathrm{Sp}}=\mathsf{TI}$.
In the reduction from ordinary three-tensors each side length doubles
and every new coordinate outside the original block is zero.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{fm:extension} to the three primal inclusions.
The reverse reduction is the symplectic case of
\cite[Theorem~1.4]{CGQTZ}. It also follows by recording the three
alternating forms as in Proposition~\ref{fm:labels}.
\end{proof}

This answers the symplectic part of \cite[Open Question~1.8]{CGQTZ}.
The reverse implication in the padding argument uses every actual
support, so it does not require the inputs to be concise. Theorem~\ref{thm:correction} extends the recovery argument to mixed
slots over rings. Section~\ref{sec:transport} also quantifies the
effect of deficient supports on transporter counts.

\begin{corollary}\label{fm:signatures}
The symplectic orbit problems for all five signatures of
\cite[Definition~1.2]{CGQTZ} are complete for ordinary tensor
isomorphism. The same holds for one tensor of any fixed order
$d\geq 3$ with independent symplectic mode groups.
\end{corollary}

\begin{proof}
Writing juxtaposition for tensor product, the signatures are
\[
   UVW,\quad UUV,\quad UU^*V,\quad UUU^*,\quad UUU.
\]
The map $w\mapsto\omega(w,-)$ identifies a symplectic space
equivariantly with its dual. For the lower reduction start with three
independent ordinary spaces. For each name take the direct sum of
the spaces assigned to its positions and then the hyperbolic double
of that sum. Put each slot in its own primal summand and apply the
equivariant identification at each requested dual position.
Independent changes on the original spaces lift by direct sum followed
by the hyperbolic lift. Conversely, undo the identifications. In each
position the ambient change carries the source support onto the target
support in that same position. Extending each restriction in the
corresponding original space gives three independent changes. There
is no need to force the ambient map to respect the whole direct sum
decomposition. For the upper reduction record one alternating form
per name together with the tensor.

For order $d>3$ append fixed nonzero vectors in independent symplectic
planes to a primal padded three-tensor. If the tensor is nonzero, the
one-dimensional supports of the appended slots force any comparison
to act by a scalar in each of them. The product of those scalars can
be absorbed on the target primal block by the lift of a scalar map
in the first mode. The zero tensor compares only with itself. In the
other direction, replace two slots at a time by a fresh space $Z$
identified with their tensor product. Record the identification
$X\otimes Y\to Z$ as a tensor in $X^*\otimes Y^*\otimes Z$.
Its preservation forces the change on $Z$ to be the tensor product
of the two prescribed changes. Continue until every tensor has order
at most three, retaining the original forms. The number of auxiliary
tensors depends only on $d$ and their dimensions are polynomial in the
dense input size. Apply the fixed-system theorem once more.
\end{proof}

\subsection{Further families of stabilizers}

Here are applications to the other form-preserving groups asked about
in \cite[Open Question~1.11]{CGQTZ} and to the parabolic direction
of the same paper. In each case Proposition~\ref{fm:labels} gives
the upper reduction. We describe the extensions that give hardness.

\paragraph{Arbitrary extra blocks.}
For the full isometry group of the form with matrix
\[
   \begin{pmatrix}0&I_n\\ \lambda I_n&0\end{pmatrix}\oplus C
\]
use $\diag(g,g^{-T},I)$. This works for every scalar $\lambda$,
including zero, and for an arbitrary square matrix $C$. Another
construction allows an orthogonal direct summand $D\otimes C$ in
a form, meaning both cross terms with the complementary summand
vanish. Suppose $D$ is symmetric with $n$ explicitly given
hyperbolic pairs and $C$ is any bilinear form on a nonzero space.
Act on the two halves of the hyperbolic pairs by $g,g^{-T}$,
fix their orthogonal complement, and tensor the resulting map with
the identity on the space of $C$. Extend by the identity on the
remaining summands. The first half tensored with a fixed nonzero
vector supports the natural action of $g$.

\paragraph{Real signatures.}
For a form of signature $(p,q)$ let $e_i,f_i$ be standard positive
and negative basis vectors. The pairs
$e_i+f_i,(e_i-f_i)/2$ for $1\leq i\leq\min(p,q)$ are hyperbolic.
A family supplying at least $n$ pairs in polynomial dimension suffices,
for instance the signatures $(n+c,n)$ for fixed $c\geq0$.

\paragraph{The standard dot product.}
Over an odd finite field of size $q$ the sets of squares and of
minus one minus squares each have $(q+1)/2$ elements. Their intersection
gives $a^2+b^2=-1$. The graph of
$\left(\begin{smallmatrix}a&b\\ b&-a\end{smallmatrix}\right)$
in dimension four is a totally isotropic plane since the two columns
have Gram matrix $-I_2$. If $X$ is a basis matrix for this plane,
choose $Y$ with $X^T Y=I_2$ and replace $Y$ by
$Y-X(Y^TY)/2$. Its columns are now isotropic and mutually orthogonal,
and the pairing with $X$ is unchanged. Repeating this four-dimensional
construction supplies as many hyperbolic pairs as needed. For even
characteristic use the vectors $(1,1,0),(0,1,1)$ in dimension three.
They span a nonsingular alternating plane, so one can act on each
half of the sum of these planes and fix the orthogonal complement.
Thus standard bilinear orthogonal tensor isomorphism is complete for
$\mathsf{TI}$ over every fixed finite field. In characteristic two
this group is defined by the dot product itself. Preserving a specified
quadratic refinement is a different condition.

\paragraph{Flags.}
The stabilizer of the first $n$ coordinates in dimension $2n$ admits
$\diag(g,I_n)$. More generally a flag with a successive quotient of
dimension at least $n$ admits such a lift on an $n$-plane in a
splitting of that quotient. When several flags and forms are imposed
simultaneously, the useful subspaces can be harder to recognize.
The next criterion detects exactly when such a plane exists.

\subsection{An intrinsic converse for simultaneous constraints}

Let $\operatorname{char}k\ne2$ and let $G$ be the full group on $W$
preserving a labelled family of bilinear forms and subspaces and
commuting with a labelled family of endomorphisms. Inside
$\End(W)\times\End(W)^{\mathrm{op}}$ form the algebra $A$ of pairs
$(X,Y)$ whose two entries preserve every indicated subspace, commute
with every indicated operator and satisfy
\begin{equation}\label{fm:adjoint}
 B(Xu,v)=B(u,Yv),\qquad B(Yu,v)=B(u,Xv)
\end{equation}
for each indicated form $B$ and all $u,v$. Both equations matter for
general bilinear forms. Multiplying pairs as $(XX',Y'Y)$ preserves
these equations. Exchange of coordinates gives an involution $*$,
that is, a $k$-linear anti-automorphism of square one.
The elements satisfying $a^*a=aa^*=1$ are precisely $(g,g^{-1})$
for $g\in G$, by substitution in \eqref{fm:adjoint}.

The use of algebras with involution to describe isometries goes back
to the structure theory of classical groups. For an algorithmic
treatment of adjoint algebras of Hermitian maps over finite fields of
odd order see Brooksbank and Wilson \cite{fmBW}. Our question concerns
the existence of a prescribed natural representation inside the given
action. We allow singular forms and impose no compatibility on the
initial choices of extensions.

Let $J$ be the Jacobson radical of $A$, and give
$D_n=M_n(k)\times M_n(k)^{\mathrm{op}}$ its exchange involution.
We use the standard structure theorem for finite-dimensional algebras.
The radical is nilpotent and contains every nilpotent two-sided ideal,
so it is stable under any involution. The quotient is a finite product
of simple algebras, each a matrix algebra over a division algebra.

\begin{theorem}\label{fm:criterion}
For $n\geq2$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some $n$-plane $U\subset W$ has the property that each
$g\in\GL(U)$ extends individually to an element of $G$.
\item There is an injective homomorphism of algebras with involution
$D_n\to A/J$, with no requirement that it preserve the identity.
\item On some $n$-plane the extensions can be chosen by an algebraic
group homomorphism $\GL_n\to G$ with an invariant complementary
subspace in $W$.
\end{enumerate}
In fact every plane in \textup{(i)} admits the coherent extensions
in \textup{(iii)}.
\end{theorem}

This is a criterion for the subspace construction. It draws no
conclusion about the complexity of finding the decomposition or about
reductions that use other constructions. We first isolate the lifting
argument. It is a special case of the ideas behind invariant
Wedderburn factors \cite{fmTaft}. Lifting just the indicated factors
avoids any separability condition on the rest of the quotient.

\begin{lemma}\label{fm:lift}
For a unital $k$-algebra $E$ with involution and a nilpotent
involution-stable ideal $I$, any homomorphism of algebras with
involution $D_n\to E/I$ lifts to one into $E$.
\end{lemma}

\begin{proof}
Adjoin a direct factor $k$ to $D_n$, with identity involution on
this factor. Map its identity to the complement of the image of the
identity of $D_n$. This produces a unital map from $R=D_n\times k$.
We lift it successively from $E/I^a$ to $E/I^{a+1}$. At one step
the kernel $M=I^a/I^{a+1}$ satisfies $M^2=0$.

Choose a unital linear lift $s$ and average it with $x\mapsto s(x^*)^*$.
Multiplication by $s(x)$ on the two sides makes $M$ an $R$-bimodule,
since defects of multiplicativity lie in $M$ and annihilate $M$.
For $f(x,y)=s(x)s(y)-s(xy)$, associativity gives
\[
     x f(y,z)-f(xy,z)+f(x,yz)-f(x,y)z=0 .
\]
Use transpose to identify the opposite matrix factor with an ordinary
matrix algebra. In each matrix factor take
$\sum_i E_{i1}\otimes E_{1i}$ using its matrix units. Add these
two tensors and the scalar idempotent tensored with itself to obtain
$\sum u\otimes v$ with
\[
    \sum uv=1,\qquad \sum xu\otimes v=\sum u\otimes vx .
\]
The second equality follows by testing $x$ on matrix units.
Put $h(x)=\sum u f(v,x)$. Then $h(1)=0$ and
\begin{align*}
 xh(y)-h(xy)+h(x)y
 &=\sum u\bigl(f(vx,y)-f(v,xy)+f(v,x)y\bigr)\\
 &=\sum uv f(x,y)=f(x,y).
\end{align*}
The map $x\mapsto h(x^*)^*$ solves the same equation because
$f(x,y)^*=f(y^*,x^*)$. Average these two solutions. With the averaged
$h$, the lift $s-h$ is unital, multiplicative and respects the
involution. Here the quadratic correction $h(x)h(y)$ vanishes in
$M^2$. Nilpotence terminates the iteration. Restrict to $D_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fm:criterion}]
Assume (i). Fix a basis of $U$ and let $C$ be the linear span inside
$A$ of the pairs $(h,h^{-1})$ for $h\in G$ that preserve $U$.
These pairs form a group closed under the involution, so $C$ is a
unital subalgebra with involution. Restricting both coordinates to
$U$ gives a homomorphism $\rho:C\to D_n$ whose image contains
$(g,g^{-1})$ for every $g\in\GL_n(k)$. The invertible matrices
span $M_n(k)$. Subtracting the identity from a transvection produces
an off-diagonal matrix unit, and changing one diagonal entry of the
identity to $-1$ gives the remaining units by subtraction and scaling.

Both projections of $\rho(C)$ are therefore onto. Its intersection
with the first factor is an ideal of that factor by surjectivity.
If nonzero, this ideal is the full factor and the image is all of
$D_n$. Otherwise the second projection is bijective, and equality of
dimensions gives the same conclusion about the first projection.
In this last case $\rho(C)$ is the graph of an isomorphism from the
first factor to the opposite matrix algebra. Composing with transpose
gives an automorphism of $M_n(k)$ taking $g$ to $g^{-T}$.

Every $k$-algebra automorphism of $M_n(k)$ is inner. Indeed, for the
images $F_{ij}$ of the matrix units choose $0\ne w\in F_{11}k^n$.
Applying $F_{1j}$ tests independence of the vectors $F_{i1}w$,
which form the required basis. Thus the graph would supply a
nondegenerate bilinear form $b$ invariant under every $g$.
Changing the sign of a single basis vector kills each off-diagonal
entry of $b$. Applying $e_j\mapsto e_j+e_i$ to $b(e_j,e_i)$
with $j\ne i$ then kills $b(e_i,e_i)$. This contradiction works
also in dimension two. We conclude that $\rho$ is onto.

The radical of $C$ maps to zero, as its image is a nilpotent ideal
of $D_n$. In $C/\operatorname{rad} C$ the kernel of the induced
map is a product of simple factors. The complementary product is
involution-stable by uniqueness and maps isomorphically to $D_n$.
By Lemma~\ref{fm:lift} its inverse lifts to a map $\iota:D_n\to C$
with $\rho\iota=1_{D_n}$ as maps. The intersection of $\iota(D_n)$
with $J$ is a nilpotent ideal in the semisimple algebra $\iota(D_n)$,
hence zero. Composing with $A\to A/J$ proves (ii).

Starting instead with (ii), lift the given embedding to
$\iota:D_n\to A$ by the same lemma. In either construction put
$e=\iota(1)$ and consider
\[
      u(g)=1-e+\iota(g,g^{-1}).
\]
This is a group homomorphism into the unitary elements of $A$,
since $e^*=e$ and $1-e$ annihilates the image on both sides.
Its first projection is an algebraic representation into $G$.
The matrix entries are regular on $\GL_n$, and the defining
identities hold over every extension field.

The first projection must act nontrivially on at least one matrix
factor, since the involution exchanges the coordinates. If needed,
precompose $\iota$ with $(X,Y)\mapsto(Y^T,X^T)$ to make the first
factor visible. Write $F_{ij}$ for its matrix units on $W$.
For $0\ne w\in F_{11}W$, the vectors $F_{i1}w$ again span a copy
of the natural module. Complete $w$ to a basis of $F_{11}W$.
The corresponding copies form a direct sum equal to the image of
the first factor's identity, by the matrix-unit identities. The
other copies, the image of the second factor's identity and the
image of $1-e$ supply an invariant complement. For the section
constructed from (i) the first factor already acts on the original
$U$ by its ordinary matrices. Taking $w$ to be the first basis
vector of $U$ recovers $U$ itself. This proves (iii) and the last
assertion. Clearly (iii) implies (i).
\end{proof}

\begin{corollary}\label{fm:split}
Suppose $A/J$ is a product of full matrix algebras over $k$.
Assign an exchanged pair of size $m$ the number $m$. Assign a fixed
factor the Witt index of its adjoint form. For $n\geq2$ the conditions
of Theorem~\ref{fm:criterion} hold exactly when the largest assigned
number is at least $n$.
\end{corollary}

\begin{proof}
A projection of an embedding onto an orbit of factors is either
zero or injective, since exchange leaves no proper nonzero ideal of
$D_n$ stable. For exchanged factors identify the second with the
opposite of the first by the involution. Matched $n$ by $n$ corners
work for $m\geq n$. Conversely a nonzero matrix-factor action needs
at least $n$ dimensions by the matrix-unit argument.

On a fixed factor the involution has the form $X\mapsto B^{-1}X^TB$
by innerness after composing with transpose. Squaring shows
$B^T=\lambda B$ with $\lambda^2=1$. Thus the corresponding form is
symmetric or alternating. If $p$ is the image of the first central
idempotent of $D_n$, then $p^*p=0$. Consequently $\im p$ is totally
isotropic and has dimension at least $n$. Conversely an isotropic
$n$-plane extends to $n$ hyperbolic pairs. To see this, choose dual
partners with cross-pairing matrix $I$ and let $C$ be their Gram
matrix. If $B^T=\lambda B$, add the original vectors times the
coefficient matrix $-\lambda C/2$ to the partners. Their new Gram
matrix is zero. On the two halves act by $X$ and $Y^T$ for
$(X,Y)\in D_n$, using zero on the orthogonal complement. The
adjoint interchanges the two inputs, as required.
\end{proof}

For a single flag without other constraints the two entries of $A$
are independent block triangular matrices, with opposite multiplication
on the second. The strictly block triangular ideals are nilpotent,
and the diagonal quotient is semisimple. Hence the numbers in
Corollary~\ref{fm:split} are exactly the successive quotient dimensions.
Even an arbitrarily long complete flag cannot supply a plane of
dimension two by combining different one-dimensional quotients.

\section{Transporters over rings and in families}\label{sec:transport}

An isometry of a doubled space can carry the occupied part of one half
into that same half without preserving the whole half. This freedom has
two consequences. First, a transporter for padded tensors may need
correction before we can read off an ordinary change of basis. Second,
many padded transporters can implement exactly the same maps on the
occupied slots. We give an explicit correction over semilocal rings,
describe the extra parameters by a space of complementary submodules,
and calculate how they appear in a family of bilinear forms. Throughout
we allow one change of basis to act both on vectors and on covectors.

\subsection{Correcting a transporter on both halves}

Let $R$ be a commutative ring, and let $V_i$ be finitely many finite
free $R$-modules. A record $x$ is a finite list of tensors, each in a
specified word of factors $V_i$ and $V_i^*$. We compare two records
$x,y$ of the same type. An ordinary transporter is a tuple
$g_i\in\GL(V_i)$ taking $x$ to $y$, with $g_i^{-T}$ acting in every
dual occurrence. At a single name write $V=V_i$ and $n=\rank V$.

For an occurrence of $V$, expand the tensor in bases of all the other
factors. Its coefficients in $V$ are the columns of the flattening
at that occurrence. Write $P\subset V$ for the sum of their spans
over all primal occurrences in the list. Define $Q\subset V^*$ from
the dual occurrences in the same way. Use $P',Q'$ for the target.
Empty sums are zero. An invertible change in the other factors
recombines the columns by an invertible matrix. Thus the maps in the
chosen slots carry the respective source supports onto the target
supports. After scalar extension we always take the images of the
extended columns in the new ambient modules. An inclusion such as
$P\subset V$ need not stay injective upon tensoring with a test algebra.

In $H(V)=V\oplus V^*$ put vectors in the first half and covectors
in the second. Write $j$ for the resulting embedding of records.
At each name choose either the alternating form with matrix $J$
or the split quadratic form $q$, where
\[
 J=\begin{pmatrix}0&I\\-I&0\end{pmatrix},
 \qquad q(v,\alpha)=\alpha(v).
\]
Use the full isometry group of the chosen form. In the quadratic
case we require preservation of $q$ itself, a distinction that matters
in characteristic two. Every ordinary change of basis lifts by
\[
 D(g)=\diag(g,g^{-T}).
\]
This map preserves both forms. A padded transporter acts on all
occurrences of a name by a single isometry of its doubled space.

\begin{theorem}[Simultaneous correction]\label{thm:correction}
Suppose $R$ is semilocal. For every padded transporter from $j(x)$ to
$j(y)$ there exists an ordinary transporter from $x$ to $y$ whose lift
agrees with the given transporter on both source supports at every name.
Conversely, every ordinary transporter lifts over any commutative ring.
\end{theorem}

\begin{proof}
We solve the extension problem separately at each name. In fact we
need only that the isometry
\[
 w=\begin{pmatrix}A&B\\C&D\end{pmatrix}
\]
sends $P$ into the first half and $Q$ into the second. These conditions
say $CP=0$ and $BQ=0$. For a transporter we also have $AP=P'$ and
$DQ=Q'$ by the covariance of flattening images.

Write $\sigma=-1$ for the alternating form and $\sigma=1$ for the
polar bilinear form of $q$. In either case preservation of the
bilinear pairing gives
\[
 D^TA+\sigma B^TC=I,\qquad D^TB+\sigma B^TD=0 .
\]
For any auxiliary matrix $U$ put
\begin{equation}\label{tr:correction}
 g=A+BUC .
\end{equation}
Then $g|_P=A|_P$. For $\beta\in Q$ we have $\beta^TB^T=0$, and the
two displayed identities give
\[
 (D\beta)^Tg=\beta^TD^TA+\beta^TD^TBUC=\beta^T .
\]
Thus as soon as $g$ is invertible we obtain $g^{-T}|_Q=D|_Q$ as well.

Fix a maximal ideal and work over its residue field, retaining the block
letters. Since $w$ is invertible, $C$ is injective on $\ker A$ and
$\im A+\im B=V$ in the residue space. Lift a basis of the cokernel through $B$ and let $W$ be the span
of its images under $B$. Then $W\subseteq\im B$ and
$V=\im A\oplus W$. Choose an isomorphism
$\ker A\to W$, lift it through $B$, and transport the resulting map
along $C|_{\ker A}$ to define $U$ on $C(\ker A)$. Extend $U$ by zero
on a complement. Now $BUC$ takes values in $W$ and restricts to the
chosen isomorphism on $\ker A$. Projecting $g$ along $W$ gives $A$.
It follows first that $\ker g\subseteq\ker A$, then that $\ker g=0$.

There are only finitely many maximal ideals. Apply the Chinese
remainder theorem to the entries of $U$ \cite[Lemma~10.15.4]{trStacks}.
The determinant of \eqref{tr:correction} is now a unit, so the corrected
map has the desired two restrictions over $R$.

To check a tensor equation, replace the slot maps in turn. The
difference in one slot kills each column in that slot before the
other maps are applied, hence kills the tensor even after those maps
are applied. This argument works for repeated names and for supports
with torsion. In particular it requires no embedding of a tensor
product of support modules into the ambient tensor product. Applying
the lift $D(g)$ to each name proves the converse.
\end{proof}

\begin{example}[A global obstruction to literal doubling]\label{tr:sphere}
Let $x=(x_1,x_2,x_3)^T$ and take
\[
 R=\mathbb R[x_1,x_2,x_3,t,t^{-1}]
       /(x^Tx-1,\ t^2-1-x_3^2).
\]
Consider the single tensors $e_1\otimes 1\otimes 1$ and
$x\otimes 1\otimes 1$ with three independent names of ranks $3,1,1$.
They have a global symplectic transporter after doubling. Indeed, over
$R[\mathrm i]$ with $\mathrm i^2=-1$ and the usual conjugation put
\[
 a=e_1+\mathrm i e_2,\qquad
 u=t^{-1}\bigl(a-x(x^Ta)\bigr),\qquad v=\overline{x\times u}.
\]
The cross product is extended bilinearly. We have $x^Tu=0$ and
$u^*u=(2-x_1^2-x_2^2)/t^2=1$. The vector $v$ is Hermitian orthogonal
to both columns, and its squared norm is
$(x^*x)(u^*u)-(x^*u)(u^*x)=1$ by expansion of the two-row minors.
Thus $[x\ u\ v]=M+\mathrm i N$ is unitary. Its realification
$\left(\begin{smallmatrix}M&-N\\N&M\end{smallmatrix}\right)$
preserves $J$ and sends primal $e_1$ to primal $x$. Use the identity
in the remaining names.

By Theorem~\ref{thm:correction} the original records are equivalent
over every localization at a prime. A global ordinary transporter
would give an invertible matrix over $R$ with first column $x$, after
absorbing the two unit scalars. Evaluate at each point of the real
unit sphere with $t=\sqrt{1+x_3^2}$. The orthogonal projection of the
second column to $x^\perp$ is continuous and never zero, by linear
independence. Normalizing gives a unit tangent field $F$. The map
\[
 (x,s)\longmapsto \cos(\pi s)x+\sin(\pi s)F(x)
 \qquad (0\leq s\leq1)
\]
would join the identity of $S^2$ to the antipodal map, whose degrees
are $1$ and $-1$ respectively
\cite[\S2.2, pp.~134--135, Theorem~2.28]{trHatcher}.
This rules out the global matrix. The obstruction concerns the literal
embedding into the two halves.
\end{example}

\subsection{A local product for the transporter scheme}

Let $Z$ denote the ordinary transporter scheme of $x,y$ over $R$ and
$X$ the padded transporter scheme. Both are defined inside products of
general linear groups by the corresponding equations, interpreted over
all commutative $R$-algebras. For quadratic forms we compare polynomial
coefficients. We retain the scheme structures, including nilpotents.

Call a rank $n$ direct summand of $H(V)$ a \emph{half} if the alternating
form vanishes on it in the symplectic case, or if $q$ vanishes on it
in the quadratic case. Ranks are understood locally. Define
$\Pi(P',Q')$ to parametrize ordered pairs of halves $(L,L')$ with
\[
 L\oplus L'=H(V), \qquad P'\subseteq L,\qquad Q'\subseteq L'.
\]
Here and below the two supports are embedded in their respective
standard halves. This is a locally closed incidence scheme in a pair
of Grassmannians \cite[\S27.22, Lemma~27.22.1]{trStacks}. Vanishing
of the forms and vanishing of the support generators in the tautological
quotients are closed conditions. Complementarity is open. Take
$\Pi=\prod_i\Pi(P'_i,Q'_i)$ over the base.

\begin{theorem}\label{tr:product}
Over every commutative base ring the morphism $X\to\Pi$ taking the
images of the standard halves is Zariski locally a product with
fiber $Z$. In particular, on an open cover by schemes $U\subseteq\Pi$
there are isomorphisms $X\times_\Pi U\simeq Z\times_R U$ over $U$.
\end{theorem}

\begin{proof}
Covariance gives the incidence conditions. Over the space of pairs
the universal halves pair perfectly, since they are complementary
and the ambient pairing is perfect. Locally choose a basis of the first
and the paired basis of the second. They give an isometry $w$ taking
the standard halves to the universal pair. In the quadratic case
the two restrictions of $q$ vanish, so the cross pairing determines
$q$ on their sum.

The map $w^{-1}$ carries $P',Q'$ into the respective standard halves.
At a local ring of the parameter space apply the extension argument of
Theorem~\ref{thm:correction} to $w^{-1}$ on these two submodules.
Extend the entries of the auxiliary matrix of
\eqref{tr:correction} to a neighborhood and restrict to the open set
where $\det(A+BUC)$ is invertible, using the blocks of $w^{-1}$.
The restriction identities hold throughout that neighborhood since
they hold for every choice of the auxiliary matrix. Thus
$wD(g)$ still realizes the universal pair and fixes both target supports
pointwise.

Make these choices simultaneously at the finitely many names and
denote the resulting tuple by $s$. It fixes $j(y)$ by the column
argument. For any padded transporter $m$ above the chosen neighborhood,
$s^{-1}m$ preserves the two standard halves separately. The cross
pairing forces each block diagonal map of this kind to be $D(h)$
for a unique $h$. The transport equations then say precisely that the
tuple $h$ carries $x$ to $y$, since the embedding of each tensor word
has a coordinate retraction. The inverse map is $h\mapsto sD(h)$.
The two formulas are natural on test algebras, proving the claim.
\end{proof}

The local product explains why a global conclusion about $R$-points
needs care. The image pair of a given transporter is an $R$-point of
$\Pi$, but its image in the underlying space can meet several
trivializing opens. Example~\ref{tr:sphere} detects a genuine failure
of global recovery.

\subsection{Counting complementary halves}

For each choice of form define
\[
 \epsilon=\begin{cases}
  1 &\text{for the alternating form},\\
  0 &\text{for the split quadratic form},
 \end{cases}
 \qquad c(m)=\binom m2+\epsilon m .
\]
In paired coordinates the halves transverse to a fixed half are
graphs of symmetric matrices in the symplectic case and alternating
matrices in the quadratic case. Indeed, the alternating pairing on
two graph vectors measures the skew part of the matrix. In the
quadratic case the restriction is the polynomial $z^THz$, whose
coefficients impose $H_{ii}=0$ and $H_{ij}+H_{ji}=0$. Thus both
descriptions hold in characteristic two.

We recall why such graph charts are available. Over a field choose
a basis $e_i$ of a half and vectors $f_j$ paired to it by
$\langle e_i,f_j\rangle=\delta_{ij}$. In the symplectic case adjust
each $f_j$ by a combination of $e_i$ for $i<j$ to make it perpendicular
to the earlier $f_i$. In the quadratic case use the polar form for
this step and then subtract $q(f_j)e_j$ to make the adjusted vector
singular. Earlier pairings stay unchanged. This gives a complementary
half. The same argument works locally for a family, by choosing local
frames and lifts through the surjection to the dual of the given half.
In particular choices of complements needed over a parameter space can
be made Zariski locally.

\begin{corollary}\label{tr:smooth}
Over a field $k$ the space $\Pi$ is smooth of dimension
\[
 \delta=\sum_i\bigl(c_i(n_i-\dim P'_i)+c_i(n_i-\dim Q'_i)\bigr),
 \qquad n_i=\dim V_i.
\]
If a $k$-point $m$ of $X$ corresponds to $(z,p)$ in a local product
of Theorem~\ref{tr:product}, there is an isomorphism
\[
 \widehat{\mathcal O}_{X,m}
 \simeq \widehat{\mathcal O}_{Z,z}[[u_1,\ldots,u_\delta]] .
\]
\end{corollary}

\begin{proof}
Halves containing $P'$ correspond to halves of $(P')^\perp/P'$.
This quotient is split of half-dimension $n-\dim P'$ by choosing a
basis of $V$ adapted to $P'$ and using its dual basis. The analogous
description holds for $Q'$. Complementarity cuts out an open set in
the product. The graph charts over a geometric point give the stated
dimension and smoothness. At a rational pair we can choose the charts
over $k$, obtaining an open neighborhood in affine space. Completing
the local product gives the displayed power series ring, even when
$Z$ is nonreduced.
\end{proof}

For one name now put $E=P'$, $F=Q'$ over $k$ and write
\begin{equation}\label{tr:parameters}
 t=\rank(F\times E\longrightarrow k),\qquad
 a=\dim E-t,\qquad b=\dim F-t,\qquad d=n-t-a-b ,
\end{equation}
where the pairing is evaluation. Set
\[
 \Phi_{a,b,d}(s)=
 s^{d(a+b)+c(a)+c(b)+c(d)}
 \prod_{\ell=1}^{d}(1+s^{\ell-1+\epsilon}).
\]
These parameters retain the interaction of the two supports. For
instance, two one-dimensional supports in opposite halves can pair
perfectly or annihilate one another. For $n=2$ in the symplectic case
these give $d=1$ and $d=0$, respectively. Both spaces of pairs
have dimension two. Their point counts over a field of size $s$
are $s(s+1)$ and $s^2$, respectively.

\begin{theorem}\label{tr:class}
In the Grothendieck ring of varieties over $k$, with
$\mathbb L=[\mathbb A^1_k]$, one has
\[
 [\Pi(E,F)]=\Phi_{a,b,d}(\mathbb L),\qquad
 [X]=[Z]\prod_i\Phi_{a_i,b_i,d_i}(\mathbb L).
\]
The class of a scheme here means the class of its reduction, and each
factor uses the form at its own name. For finite $k$ the identical
formulas count rational points upon replacing $\mathbb L$ by $|k|$
and each class by its point count.
\end{theorem}

\begin{proof}
Use a decomposition $V=U\oplus A\oplus B\oplus D$ of dimensions
$t,a,b,d$ such that
\[
 E=U\oplus A,\qquad F=U^*\oplus B^* .
\]
To construct it, split off subspaces of $E,F$ in perfect pairing,
using the annihilator of the chosen dual subspace as the complement
of $U$. The residual covectors vanish on $A=E\cap F^\perp$.
Choose $B$ paired perfectly to these covectors and complete $A$
inside their common kernel by $D$. This construction also proves
$d\geq0$.

The prescribed pair contains $U$ in the first half and $U^*$ in the
second. Remove $H(U)$ from the discussion. Indeed the first half
lies in $U^\perp$ and contains $U$, so it splits as $U$ plus its
intersection with the remaining hyperbolic space. The second splits
in the dual fashion. In the remaining space the first half equals
$A\oplus N$, with $N$ a half in $H(B)\oplus H(D)$. Since the second
half must contain $B^*$, we require $N\cap B^*=0$.

Projection $N\to B$ is onto. A covector in $B^*$ killing its image
would belong to $N^\perp=N$. The kernel has dimension $d$ and projects
injectively to $H(D)$ since $N$ misses $B^*$. Its image $K$ is a
half there, because on $B^*\oplus H(D)$ the form comes from $H(D)$.
The maps taking these kernels and images are regular on the stated
locus by constant rank, as can also be seen by local elimination at
an invertible minor.

Locally on the space of $K$ choose a complementary half $K'$. Then
$N$ is transverse to $B^*\oplus K'$ and is a graph from $B\oplus K$
toward $B^*\oplus K'$. Its matrix in paired bases is symmetric or
alternating, with vanishing $K\times K$ block. That vanishing says
exactly that the kernel of projection to $B$ projects onto $K$.
Conversely every such graph gives the required $N$. This accounts
for $c(b)+bd$ free entries. For the second half use the complement
$A^*\oplus B^*\oplus K'$ of $A\oplus N$. All complementary halves
are graphs from this complement toward $A\oplus N$. Containing
$B^*$ requires the graph map to kill $B^*$, leaving $c(a+d)$
entries. This also proves sufficiency of the condition that $N$
miss $B^*$.

Write $\mathcal G_d$ for the variety of halves in a split space
of dimension $2d$. The two graph descriptions show that the class
we seek is
\[
 \mathbb L^{c(b)+bd+c(a+d)}[\mathcal G_d].
\]
For $d>0$ fix a singular line in one standard half. Members containing
it form $\mathcal G_{d-1}$ by the perpendicular quotient. Members
missing it are given by the first graph construction, taking $B^*$
to be this line and the remaining hyperbolic space to have dimension
$2(d-1)$. The number of free entries is $d-1+\epsilon$. Consequently
\[
 [\mathcal G_0]=1,\qquad
 [\mathcal G_d]=(1+\mathbb L^{d-1+\epsilon})[\mathcal G_{d-1}].
\]
All uses of multiplicativity here follow by cutting a finite
trivializing open cover into disjoint locally closed pieces.
Expanding $c(a+d)$ now gives the formula, and
Theorem~\ref{tr:product} supplies the factor $[Z]$. The graph
parameters and local product work over the ground field, so the
same calculation counts finite-field points.
\end{proof}

For example, if only primal slots occur and the target has full
support at each name, then $a=n$ and $b=d=0$. In the symplectic case
the factor per name is $|k|^{n(n+1)/2}$ over a finite field. If both
supports fill their halves the factor is one, since every transporter
already preserves both halves.

\subsection{Finite local rings and supports with torsion}

Suppose now that $R$ is finite local with maximal ideal $\mathfrak m$
and residue field $k$ of order $q_0$. A nonzero support can have zero
image in the residue space. For instance, $\mathfrak m V$ has this
property, and if $\mathfrak m\ne0$ no functional killing $\mathfrak m V$
can have a unit entry. To retain the necessary information define
\[
 E=\bigl(\overline{\operatorname{Ann}(P')}\bigr)^\perp,\qquad
 F=\bigl(\overline{\operatorname{Ann}(Q')}\bigr)^\perp .
\]
Take each annihilator in the dual of the corresponding ambient
free module over $R$, reduce its elements in the residue dual space,
then use ordinary annihilation over $k$. For a support $S$ let $h(S)$
be the cardinality of the additive group of matrices with entries in
$\mathfrak m$ that kill $S$ and are symmetric in the symplectic case,
alternating in the quadratic case. The matrices represent forms on
the ambient half of $S$, so congruence under a change of basis makes
the cardinality independent of the chosen coordinates.

\begin{theorem}\label{tr:localcounts}
Use \eqref{tr:parameters} for these $E,F$ at each name. Then
\[
 |X(R)|=|Z(R)|\prod_i
    h(P'_i)h(Q'_i)\Phi_{a_i,b_i,d_i}(q_0).
\]
\end{theorem}

\begin{proof}
An $R$-point of $\Pi$ factors through some trivializing open from
Theorem~\ref{tr:product}, since any open neighborhood of the closed
point of a local spectrum is the whole spectrum. Each such point
therefore contributes $|Z(R)|$ transporters. We count the pairs at
one name.

If a half contains $P'$, the rows defining this direct summand
restrict on the primal space to elements of $\operatorname{Ann}(P')$.
Their reductions vanish on $E$. The quotient by the summand is free
over the local ring \cite[Theorem~10.85.4]{trStacks}, so the reduced
rows still define its reduction. Thus the reduced half must contain
$E$. Conversely lift a basis of $\overline{\operatorname{Ann}(P')}$
to actual annihilators. These rows have a unit minor and can be
completed to a basis of the dual. Their common kernel $V_E$ is a
free summand containing $P'$ and reducing to $E$.

Fix a residue half containing $E$. In a primal basis adapted to
$V_E$, remove $H(V_E)$ and work in its hyperbolic complement. Over
$k$ the prescribed half splits off $E$, and the remaining half
admits a paired basis completion as above. We claim that we can
lift this paired basis to an isometric basis over $R$. For a
symplectic pair choose lifts with unit pairing and normalize the
second by that unit. For a quadratic pair begin with lifts $x,y$
and polar pairing $b(x,y)$ a unit. To make the first vector singular,
solve
\[
 q(x)+s b(x,y)+s^2q(y)=0,\qquad s\in\mathfrak m .
\]
Starting with $s=0$ modulo $\mathfrak m$, a correction in
$\mathfrak m^j$ kills the error modulo $\mathfrak m^{j+1}$ by division
by the unit $b(x,y)+2s q(y)$. This terminates by nilpotence of
$\mathfrak m$ \cite[Lemma~10.53.4]{trStacks}. Replace $x$ by $x+sy$,
normalize the pairing to one by rescaling $y$, and then subtract
$q(y)x$ from $y$. In both cases projection perpendicular to the
lifted pair leaves the prescribed residues of all remaining basis
vectors unchanged. Iterating gives the desired lift.

Extend the resulting isometry by the identity on $H(V_E)$. It fixes
$P'$ pointwise and carries the standard primal half to a lift of the
chosen residue half. Undoing this isometry identifies the possible
lifts containing $P'$ with graphs over the primal half reducing to
that same standard half. Their projection is invertible by reduction.
The graph matrix has entries in $\mathfrak m$, is symmetric or
alternating as appropriate, and must kill $P'$. This gives $h(P')$
choices. The dual construction gives $h(Q')$ choices for the other
half. Two lifts are complementary exactly when their reductions are,
by the determinant test. The lift counts therefore multiply, and
Theorem~\ref{tr:class} counts the allowed residue pairs.
\end{proof}

\subsection{Specialization of the bilinear form}

Return to records defined over a field $k$. Keep them fixed while
varying the bilinear form at every name with a common parameter
$\lambda$. Write
\[
 C=\begin{pmatrix}0&0\\I&0\end{pmatrix},\qquad
 B_\lambda=C^T+\lambda C .
\]
Let $\mathcal X$ over $\mathbb A^1_k$ be the transporter for the
padded records under isometries of $B_\lambda$. Write $Y$ for their
symplectic transporter at every name and $W$ for their transporter
under the split quadratic groups. The ordinary transporter $Z$ embeds
by $D$ in both. Here $\mathcal X$ includes the isometries of the
degenerate bilinear form at $\lambda=0$.

Preservation of $B_\lambda$ implies preservation of
\begin{equation}\label{tr:radicals}
 B_\lambda-\lambda B_\lambda^T=(1-\lambda^2)C^T .
\end{equation}
The left and right radicals of $C^T$ are the two standard halves in
opposite order. An invertible map preserving $C^T$ therefore preserves
both halves, and the cross pairing forces the lift $D(g)$. This
argument holds over test algebras. It identifies $\mathcal X$ with
the constant family $Z$ off $1-\lambda^2=0$. Its generic fiber has
scheme-theoretic closure $Z\times\mathbb A^1$ since this closed
subscheme has coordinate ring $k[Z][\lambda]$, torsion free over
$k[\lambda]$.

\begin{proposition}\label{tr:odd}
If $\operatorname{char} k\ne 2$, the family $\mathcal X$ is the
scheme-theoretic union of $Z\times\mathbb A^1$, $Y$ at $-1$ and
$W$ at $1$ inside the ambient product of general linear groups with
the parameter line.
\end{proposition}

\begin{proof}
Invert $1-\lambda$. Taking skew and symmetric parts imposes the
symplectic equations together with $1+\lambda$ times the equations
for the split symmetric pairing. Since $2$ is invertible, preserving
the latter pairing is equivalent to preserving $q$. On $Y$ its
equations generate the ideal $I_Z$ of $Z$, as simultaneous preservation
forces preservation of $C^T$. In $k[Y][\lambda,(1-\lambda)^{-1}]$
we have
\[
 (1+\lambda)I_Z=(1+\lambda)\cap I_Z
\]
because $1+\lambda$ is a nonzerodivisor after quotienting by $I_Z$.
This proves the union description on this open. Inverting
$1+\lambda$ exchanges the two roles and gives the description
near $1$. The opens cover the line.
\end{proof}

\subsection{The two infinitesimal orders in characteristic two}

Assume $\operatorname{char} k=2$ and set $\lambda=1+t$. Then
$B_\lambda=J+tC$ and $Z\subseteq W\subseteq Y$. For a commutative
$k$-algebra $A$, a lift of a point of $Y(A)$ to order $m$ will mean
a point of $\mathcal X$ over $A[t]/(t^m)$ with the indicated
parameter, reducing to the original point modulo $t$.

\begin{theorem}\label{tr:flag}
The special fiber is $Y$. For every $A$ the points admitting lifts
modulo $t^2$ are exactly $W(A)$, and those admitting lifts modulo
$t^3$ are exactly $Z(A)$. More precisely, after a choice of
complements over $k$ there is an isomorphism over the parameter line to the following union in
$Y\times\mathbb A^1$,
\begin{equation}\label{tr:layers}
 \mathcal X\simeq
 (Z\times\mathbb A^1)\ \cup\
 \bigl(W\times\operatorname{Spec} k[t]/(t^2)\bigr)\ \cup\
 (Y\times\{0\})
 ,
\end{equation}
where the right side is a scheme-theoretic union.
\end{theorem}

\begin{proof}
First consider points. The identity $B_\lambda(z,z)=tq(z)$ forces
the reduction of a lift modulo $t^2$ to preserve $q$. Conversely,
for each matrix $M$ of a quadratic transporter set
\[
 \Delta(M)=M^TCM-C,\qquad S=P\oplus Q\subseteq H(V).
\]
The matrix $\Delta(M)$ is alternating by preservation of $q$. Its
pairing vanishes on $S$ in either argument. Indeed, when one argument
lies in a specified standard half, $C$ in that argument is either
zero or agrees with $J$. The map $M$ respects those halves on the
occupied supports and preserves $J$ everywhere.

Choose a complement of $S$ over $k$ with an ordered basis, then
extend scalars to $A$. Restrict $\Delta(M)$ to this complement, take
the strictly upper triangular part, and pull the resulting bilinear
form back by projection along $S$. Denote its matrix by $F(M)$. Then
$F(M)+F(M)^T=\Delta(M)$ and $F(M)$ kills $S$ in both arguments.
Consequently
\[
 M\bigl(I+tJ^{-1}F(M)\bigr)
\]
acts on every occupied slot as $M$ does and preserves $J+tC$ modulo
$t^2$. In the expansion the extra terms at degree one are
$F(M)+F(M)^T$, cancelling $\Delta(M)$ in characteristic two.
This proves sufficiency at order two. For order three,
\eqref{tr:radicals} forces preservation of $t^2 C^T$ modulo $t^3$,
hence preservation of $C^T$ on reduction. Conversely a block lift
extends constantly to all orders.

We prove the scheme assertion to describe the thickness away from
individual points. In $\mathcal X$ the ideal $I$ defining
$Z\times\mathbb A^1$ is generated by the entries of $\Delta(M)$
at all names. This follows from the radical argument for $C^T$,
after transposition. Equation~\eqref{tr:radicals} gives $t^2 I=0$.
Moreover $I\cap(t^2)=0$, since multiplication by $t^2$ is injective
in $k[Z][t]$ and $t^2I=0$. Thus it suffices to identify the part
modulo $t^2$ by an isomorphism fixing the ordinary part there. Indeed
the ring of the union is the fiber product of the two quotient rings
over their common quotient by $I+(t^2)$.

Over an arbitrary test algebra with $t^2=0$ use the same triangular
operation $F(M)$ even for matrices with $\Delta(M)$ not alternating.
The polynomial transformation
\[
 M\longmapsto M\bigl(I+tJ^{-1}F(M)\bigr)
\]
is an involution, since the new matrix agrees with $M$ modulo $t$.
It preserves the action on source supports and fixes block lifts.
On the part of $\mathcal X$ under consideration, diagonal evaluation
gives $t(q(Mz)-q(z))=0$ as a polynomial identity. Thus $t\Delta(M)$
is alternating. Also $t(M^TJM-J)=0$, and the same argument on
occupied halves as before gives zero on $S$ in either argument of
$t\Delta(M)$. Hence
\[
 t\bigl(F(M)+F(M)^T\bigr)=t\Delta(M).
\]
The involution now takes the $J+tC$ equation to the $J$ equation,
retaining the quadratic equations multiplied by $t$. Conversely,
starting with the latter equations on $Y$, the same calculation
gives the $J+tC$ equation. These statements apply simultaneously at
all names. If $I_W$ is the ideal of $W$ in $Y$, the resulting ideal
in $k[Y][t]/(t^2)$ is $tI_W=(t)\cap I_W$, by comparing constant
and linear coefficients. This is precisely the last two pieces of
\eqref{tr:layers}. The involution is the identity on the overlap
with the ordinary part, which proves the claimed isomorphism.
\end{proof}

A matrix chart exhibits the two orders directly. Work in arbitrary
characteristic where the upper left block $A$ at each name is
invertible. The unique factorization there is
\[
 M=
 \begin{pmatrix}I&0\\L&I\end{pmatrix}
 D(A)
 \begin{pmatrix}I&H\\0&I\end{pmatrix},
 \qquad
 L+\lambda L^T=0,\qquad H^T+\lambda H=0 .
\]
Indeed the first block column has entries $A,LA$, and its pairing
with itself gives the equation on $L$. The lower shear is now an
isometry. Strip it off and the cross pairing forces the second
diagonal block to be $A^{-T}$. The last pairing gives the equation
on $H$. The tensor constraints say exactly that the tuple $A$ is
ordinary and $LP'=0$, $HQ=0$. To see necessity, the image of $Q$
has zero primal part, giving $AHQ=0$, and the image of $P$ has
primal part $AP=P'$ and dual part $LAP=0$. On those supports the
remaining action is $D(A)$, which also proves sufficiency.

Each shear therefore descends to a bilinear form on the corresponding
quotient. For instance, $LP'=0$ and $L^T=-\lambda L$ give
$L^TP'=0$. The other equation gives $H^TQ=0$.
In quotient dimension $m$ the $m$ diagonal entries are killed by
$1+\lambda$. Each of the $\binom m2$ opposite pairs contributes one
parameter killed by $1-\lambda^2$, the other entry being determined
by the first. In characteristic two these annihilators are $t$ and
$t^2$ respectively. The diagonal parameters disappear first, leaving
exactly the alternating graph parameters for the quadratic group.

\section{Degenerations with prescribed pole bounds}\label{sec:depth}

Let \(k\) be any field. Put \(\mathcal O=k[[t]]\), \(K=k((t))\).
Normalize the valuation by \(v(t)=1\) and set \(v(0)=+\infty\).
For a matrix write \(v(A)\) for the minimum valuation of its entries.
For \(A\) invertible over \(K\) put
\[
    \ell(A)=\max\{0,-v(A),-v(A^{-1})\}.
\]
Changing integral bases by unimodular matrices leaves this number
unchanged. It bounds the two inclusions
\[
 t^{\ell(A)}\mathcal O^n\subseteq A\mathcal O^n
                 \subseteq t^{-\ell(A)}\mathcal O^n .
\]
If the elementary divisors have valuations \(a_1\le\cdots\le a_n\),
possibly negative, then \(\ell(A)=\max\{-a_1,a_n\}\).
Indeed the valuation of the matrix of \(h\)-minors is the sum of
the first \(h\) valuations. This follows by clearing denominators,
taking Smith form and using the minors formula in both directions
for the unimodular factors. See also Stanley~\cite{StanleySmith}.

Let \(x,y\) be two records of the same mixed signature over \(k\).
An \emph{arc witness} consists of one matrix \(g_i\in\GL(V_{i,K})\)
per name such that \(g x\) is integral and its reduction modulo
\(t\) is \(y\). Here \(V_{i,K}=K\otimes_k V_i\). As before, on
each dual slot the acting matrix is \(g_i^{-T}\). Write
\[
 \mathcal B(x,y)=\{(b_i)_i\in\mathbb N_0^{\,m}:
          \text{some arc witness has }\ell(g_i)\le b_i
          \text{ for every }i\}.
\]
The set may be empty. In a padded record \(j(x)\), both kinds of
slot are vector slots of the corresponding hyperbolic space.
Use the same definition with the indicated group of isometries at
each name.

This measure concerns a particular family of changes of basis and
their inverses. In the terminology of tensor degeneration one can
also restrict \emph{which} slots vary in a family, as in the partial
degenerations of Christandl, Gesmundo, Lysikov and
Steffan~\cite{Partial}. A depth bound of zero permits an integral
family with invertible special value. Even that condition still
allows variation in higher coefficients.

\begin{theorem}[Exact recovery of pole bounds]\label{thm:depth}
For each name choose either the alternating form on \(H(V_i)\)
or the split quadratic form there. Then
\[
      \mathcal B(x,y)=\mathcal B(j(x),j(y)).
\]
The witnesses in both directions use the original parameter and
coefficient field. More precisely, given a padded witness \(u\),
one can recover an ordinary witness \(g\) satisfying, separately
for every name and \(1\le h\le\dim V_i\),
\begin{equation}\label{eq:minors}
 \min\{v(\textstyle\bigwedge^h g_i),
            v(\textstyle\bigwedge^h g_i^{-T})\}
       \ \ge\ v(\textstyle\bigwedge^h u_i).
\end{equation}
\end{theorem}

An immediate consequence is equality of the least possible maximum
depth, with value \(+\infty\) in the absence of an arc. The vector
statement also allows separate budgets, for example when certain
named spaces have to remain integral in both directions.

\subsection{Why the two halves have to be treated together}

In a pure primal problem one can project a limiting tensor onto
the primal half. At the level of arcs this need not produce
invertible maps, and with dual slots there is another difficulty.
In dimension two the alternating isometry
\[
       \begin{pmatrix}1&1\\-1&0\end{pmatrix}
\]
has diagonal blocks \(1,0\). Projecting the images of a primal
vector and a covector to their respective halves loses their
pairing. Even when both diagonal blocks are nonzero, their product
need not be one.

Instead consider the two moving halves as integral lattices.
They are complementary over \(K\) but can meet in the special
fiber. The valuation of their pairing measures how they meet.
We will distribute its elementary divisors between two maps.
We may lose directions in each map on reduction, provided those
directions are absent from the indicated slots of the target.
There is an extra compatibility condition when the two special
halves have several orders of contact. We first solve the resulting
linear problem over the residue field.

\subsection{A filtered choice over an arbitrary field}

For a descending filtration \(R=R_1\supseteq R_2\supseteq\cdots
\supseteq R_{s+1}=0\) give every subspace \(U\) the induced filtration
and write
\[
 D_a=R_a/R_{a+1},\qquad
 \operatorname{gr}_a U=(U\cap R_a)/(U\cap R_{a+1})\subseteq D_a.
\]

\begin{lemma}\label{lem:filteredchoice}
Suppose each \(D_a\) has a perfect bilinear pairing. If
\(P_0,Q_0\subseteq R\) have zero intersection, there is a subspace
\(K_0\subseteq R\) disjoint from \(P_0\) such that the pairing
\[
   \operatorname{gr}_a K_0\times \operatorname{gr}_a Q_0
          \longrightarrow k
\]
is perfect at every level. No symmetry assumption on the pairings
is required.
\end{lemma}

\begin{proof}
We induct upwards from the zero space. Suppose the required space
\(K'\) has already been obtained in \(R_{a+1}\). Its dimension is
\(\dim(Q_0\cap R_{a+1})\). In \(D_a\) abbreviate
\[
    U=\operatorname{gr}_a P_0,\quad
    m=\dim\operatorname{gr}_a Q_0,\quad
    N={}^{\perp}(\operatorname{gr}_a Q_0).
\]
The quotient \(D_a/N\) has dimension \(m\). We need a complement
\(B\) to \(N\) whose intersection with \(U\) is as small as possible.

For completeness, choose a basis of the image of \(U\) in \(D_a/N\)
and lift it inside \(U\). Extend the lifts to a section by using
any lifts of the remaining basis elements of the quotient. On the
first group of lifts, add elements of \(N\) independent modulo
\(N\cap U\), until either the lifts or those independent directions
are exhausted. No combination involving the second group of
lifts can now be in \(U\), by projection to \(D_a/N\). Among the
first group exactly the unmodified lifts contribute to the
intersection. Thus for the image \(B\) of the modified section,
\begin{align*}
 \dim(B\cap U)
 &=\max\{0,\dim U-\dim(U\cap N)-\dim N+\dim(U\cap N)\}\\
 &=\max\{0,\dim U+m-\dim D_a\}=:e .
\end{align*}
The pairing on \(B\times\operatorname{gr}_a Q_0\) is perfect.

To lift \(B\) to \(R_a\) we have available the space
\[
   R_{a+1}/\bigl(K'+(P_0\cap R_{a+1})\bigr).
\]
Its dimension is at least \(e\). Indeed the denominator is a
direct sum, and the inequality for the second entry in the maximum
reduces to
\[
   \dim(P_0\cap R_a)+\dim(Q_0\cap R_a)\le\dim R_a.
\]
Lift a basis of \(B\cap U\) into \(P_0\cap R_a\), then modify
these lifts by representatives of \(e\) independent classes in
the available space. Complete them by any lifts of the rest of
a basis of \(B\). Their span together with \(K'\) meets \(P_0\)
trivially. Projection to \(D_a\) first eliminates the complementary
basis elements, and independence of the modifying classes then
eliminates the first \(e\) coefficients. Finally \(K'\cap P_0=0\).
The intersection of the new space with \(R_{a+1}\) is \(K'\), so
all earlier choices survive.
\end{proof}

The lift in the last paragraph is essential. Two disjoint subspaces
can have equal associated graded spaces. For example, take a basis
\(e_1,e_2\) and let \(R_2=k e_2\). The lines \(k e_1\) and
\(k(e_1+e_2)\) both have the entire first graded piece as their
image. A construction imposing disjointness separately on the
graded pieces would fail on this example. The argument also
explains why no generic choice over an infinite residue field is
needed.

\subsection{The contact filtration of the moving halves}

Work at one name, write \(V=V_i\), \(W=H(V)\), \(n=\dim V\),
and suppress \(i\) in \(u_i\). Use \(\langle\ ,\ \rangle\) for
the alternating form or the polar form of the quadratic space.
In both conventions \(\langle v,\alpha\rangle=\alpha(v)\).
Inside \(W_K\) put
\[
       L=u(V_K)\cap W_{\mathcal O},\qquad
       M=u(V_K^*)\cap W_{\mathcal O}.
\]
A bar denotes reduction in the standard lattice. Both submodules
are saturated since each is the intersection with a \(K\)-subspace.
Their quotients are torsion-free and hence free over the discrete
valuation ring. Consequently they are direct summands and their
reductions are \(n\)-planes. Each is its own annihilator. This
follows over \(K\) by hyperbolicity and then over \(\mathcal O\)
by intersection. The pairing \(L\times M\to\mathcal O\) becomes
perfect after passing to \(K\).

\begin{lemma}\label{lem:contact}
For \(a\ge0\) let
\[
 L[a]=\{l\in L:\langle l,M\rangle\subseteq t^a\mathcal O\},
 \qquad
 M[a]=\{m\in M:\langle L,m\rangle\subseteq t^a\mathcal O\}.
\]
For \(a\ge1\) their images in \(\bar W\) agree. Write \(R_a\) for
this common image. Then \(R_1=\bar L\cap\bar M\), the filtration
terminates, and division of the pairing by \(t^a\) induces a
perfect pairing on the two copies of \(R_a/R_{a+1}\).
\end{lemma}

\begin{proof}
The map \(W_{\mathcal O}\to M^*\) induced by the pairing is onto
since the ambient pairing is unimodular and \(M\) splits off.
Its kernel is \(M\). Thus
\[
       L[a]=L\cap(M+t^a W_{\mathcal O}).
\]
There is the corresponding equality with \(M,L\) interchanged.
For \(a>0\) an element of \(L[a]\) and its congruent representative
in \(M\) therefore reduce to the same vector and the latter belongs
to \(M[a]\). Conversely the same argument starts in \(M[a]\).
At \(a=1\) the congruence condition is exactly equality of residues.

Take Smith bases of the pairing, with diagonal entries \(t^{a_i}\)
and \(a_i\ge0\). In each basis the lattice at level \(a\) is
generated by the basis vectors multiplied by
\(t^{\max(0,a-a_i)}\). Its image in the special fiber is thus
spanned by the indices \(a_i\ge a\), giving termination. For
representatives in \(L[a]\) and \(M[a]\), a coordinate with
\(a_i<a\) contributes order at least \(2a-a_i>a\) to the pairing.
The indices \(a_i>a\) also contribute order greater than \(a\).
After dividing and reducing, exactly the indices \(a_i=a\)
remain, with pairing matrix the identity in the two bases.
This proves well-definedness and perfection.
\end{proof}

\subsection{Integral factorization with prescribed injections}

Set
\[
   R=\bar L\cap\bar M,\qquad
   P=\bar L\cap V,\qquad Q=\bar M\cap V^* .
\]
Here the two copies of \(V,V^*\) in the intersections are the
fixed halves over the residue field. In particular \(P\cap Q=0\)
in \(\bar W\). These spaces can be strictly larger than the actual
supports of the target.

\begin{proposition}\label{prop:factor}
There are integral maps \(F:L\to V_{\mathcal O}\) and
\(G:M\to V_{\mathcal O}^*\) satisfying
\[
          (Gm)(Fl)=\langle l,m\rangle
          \quad(l\in L,\ m\in M)
\]
whose reductions are injective on \(P,Q\), respectively. They may
be chosen to restrict to the identity there.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:filteredchoice} with \(P_0=P\cap R\),
\(Q_0=Q\cap R\) and the pairings of Lemma~\ref{lem:contact}.
In \(\bar L\) take a basis adapted to \(R_a\) and to \(K_0\) at
once, by first choosing bases for the induced graded subspaces of
\(K_0\), then extending at each grade. The multiset of grades is
the multiset of Smith valuations, using grade zero for a complement
to \(R\). Denote the grades by \(a_i\) and the indices of the chosen
basis of \(K_0\) by \(I\). Every index in \(I\) has positive grade.

Lift the vectors to \(l_i\in L[a_i]\). Their reductions are a basis
so the lifts are an integral basis. Pair them with any basis of
\(M\). Row \(i\) of the matrix is divisible by \(t^{a_i}\) and
the determinant has valuation \(\sum_i a_i\). Dividing the rows
accordingly gives a unimodular matrix. Changing the basis of \(M\)
by its inverse therefore gives \(m_j\) with
\[
                 \langle l_i,m_j\rangle=t^{a_i}\delta_{ij}.
\]
This step permits the left basis to be chosen after the subspace
\(K_0\) has been found.

Let \(e_i\) and \(e_i^*\) be fixed dual bases and set
\begin{equation}\label{eq:allocate}
  F(l_i)=t^{b_i}e_i,\qquad
  G(m_i)=t^{a_i-b_i}e_i^*,\qquad
  b_i=\begin{cases}a_i&i\in I,\\0&i\notin I.\end{cases}
\end{equation}
The maps factor the pairing. The kernel of \(\bar F\) is \(K_0\)
and meets \(P\) trivially. The kernel of \(\bar G\) is spanned
by the reductions of the \(m_i\) of positive grade outside \(I\).
It lies in \(R\). In each grade its image pairs to zero on the
right of the selected left vectors. A nonzero element of this
kernel in \(Q\) would give a nonzero class of
\(\operatorname{gr}_a Q_0\) for some \(a\), orthogonal to all of
\(\operatorname{gr}_a K_0\), a contradiction.

To normalize the maps, write \(f=\bar F|_P\), \(h=\bar G|_Q\).
They are injections satisfying \((h\alpha)(fv)=\alpha(v)\).
We spell out why there exists \(c\in\GL(V)\) with
\(c|_P=f\) and \(c^{-T}|_Q=h\).
Since
\[
 f(P\cap\operatorname{Ann}Q)=f(P)\cap\operatorname{Ann}(hQ),
\]
extend \(f\) on the intersection to an isomorphism
\(\operatorname{Ann}Q\to\operatorname{Ann}(hQ)\) by completing
bases. Combine it with \(f\) on \(P\).
On the quotients the required map is the isomorphism
\(Q^*\to(hQ)^*\) dual to \(h^{-1}\) on its image. It agrees with
the map already defined modulo the annihilators. Lift the remaining
quotient basis vectors to their prescribed cosets. This gives \(c\).
Postcompose \(F,G\) by \(c^{-1},c^T\), viewed as constant integral
maps. The pairing is unchanged and the reductions now have the
required restrictions.
\end{proof}

\begin{example}[Two orders of contact]
Let \(V\) have basis \(e_1,e_2\), with the dual basis denoted by
\(f_1,f_2\) in the hyperbolic space. In the alternating case take
\(L\) spanned by \(e_1,f_2\), and \(M\) spanned by
\(e_1+t f_1,f_2-t^2e_2\). Each is a direct summand and is
Lagrangian. The displayed pairing is diagonal with entries
\(t,t^2\). These planes arise from a symplectic tuple over \(K\)
by dividing the two displayed generators of \(M\) by their
respective pairing entries. In the special fiber \(P=k e_1\) and
\(Q=k f_2\). Putting both powers on either one of the two maps
loses one of the prescribed injections. Choosing \(I=\{2\}\) in
\eqref{eq:allocate} preserves both. The argument of
Lemma~\ref{lem:filteredchoice} also allows the visible lines to
be oblique to an initially chosen Smith basis.
\end{example}

\subsection{Recovering a witness}

\begin{proof}[Proof of Theorem~\ref{thm:depth}]
For a padded witness perform Proposition~\ref{prop:factor} once at
each name. Over \(K\), compose \(u_i\) on its two original halves
with \(F_i\) and \(G_i\), respectively. Since the two resulting
square maps pair by the original evaluation, they are invertible
and equal to \(g_i,g_i^{-T}\) for a single \(g_i\).

Consider one integral output tensor of the padded family.
Generically it belongs in the product of the specified moving
halves. It therefore belongs integrally in the tensor product of
their lattices. Indeed in each slot the lattice is a direct summand,
so in the expansion by chosen complements every other component
vanishes after scalar extension and hence vanishes integrally.
This argument applies to repeated occurrences even when opposite
variances occur in the same tensor.

On reduction the output is the specified component of \(j(y)\).
At a primal slot its support is in both \(\bar L_i\) and \(V_i\),
and at a dual slot in both \(\bar M_i\) and \(V_i^*\). Taking a basis
of each intersection and completing in each slot shows that the
whole tensor lies in the product of the intersections. The
normalization in Proposition~\ref{prop:factor} now gives precisely
the component of \(y\) after reduction. Because the maps were
chosen once per name, this holds simultaneously for the list.

Each \(F_i\) extends to an integral map on the ambient lattice
by choosing a complement to \(L_i\). Extend \(G_i\) independently
using \(M_i\). Thus \(g_i\) and \(g_i^{-T}\) are each obtained by
composing \(u_i\) on the left and right with integral matrices.
The minors formula gives \eqref{eq:minors}. Taking \(h=1\) gives
the desired depth bound.

In the forward direction the diagonal lift has blocks \(g_i,g_i^{-T}\)
and inverse blocks \(g_i^{-1},g_i^T\). Its depth is exactly
\(\ell(g_i)\). The lifted tensor family has the required limit,
which completes the proof.
\end{proof}

In particular a weighted sum or maximum of the individual depths
with nonnegative weights has the same optimum on both sides. The
two inequalities in \eqref{eq:minors} concern the one recovered
map and its inverse transpose. They do not assert equality of
their full Smith spectra with that of the larger matrix.

\begin{corollary}[Direction of degeneration]\label{cor:direction}
Over an algebraically closed field the same mixed embedding
preserves and reflects membership of \(y\) in the Zariski closure
of the orbit of \(x\).
\end{corollary}

\begin{proof}
An arc gives membership by specialization. We give the converse
to make clear where the assumption on the ground field enters.
Embed the acting group as a locally closed subvariety of a
projective space and close the graph of its orbit map in the product
of that projective space with the record space. Projection to
the record space is proper and has image the orbit closure.
Choose a closed point above \(y\) and an irreducible component
through it on which the graph is dense. Such components suffice
since the closure is the union of the closures for the finitely
many components of the group. The graph is open in its closure.

If the chosen point is on the graph we can use a constant arc.
Otherwise take an affine neighborhood in this component, with
its reduced structure, and a finite Noether normalization to
\(\mathbb A^d\). The image of the closed complement of the graph
has dimension less than \(d\). Take a line through the image of
the chosen point which is not contained in that closed set.
An irreducible component of its inverse image through the point
has dimension one. The \(d-1\) defining equations give the lower
bound at the closed point and finiteness gives the upper bound.
It maps onto the line, hence meets the graph generically.
Normalize this curve and take a branch through the chosen point.
The local ring is a discrete valuation ring with residue field
\(k\) by the facts on curves in~\cite{trStacks}. Completing
gives \(k[[t]]\), as one sees by expanding successively in a
uniformizer with coefficients in \(k\). The generic point on the
graph supplies the actual group matrix over \(k((t))\). This
avoids a separability assumption on the orbit map. Apply
Theorem~\ref{thm:depth} to the resulting arc.
\end{proof}

The construction distinguishes two issues. Producing a curve from
an unspecified closure relation may require an algebraically closed
base. Starting with an actual Laurent witness over any field, the
recovery in Theorem~\ref{thm:depth} needs no choice of geometric
points at all.

\section{Equations and singularities of padded tensor varieties}
\label{sec:geometry}

Padding a tensor also embeds its orbit closure. Three questions arise about this embedding. Which equations on the smaller space extend to the larger closure? Which further equations are needed to generate its ideal? When a support drops in dimension, does smoothness survive? The first question has an answer by linear projection. The second, in characteristic zero, uses multilinear invariant theory. For the third we will compute the entire tangent space, including at points where several supports drop simultaneously.

Throughout this section $k$ is algebraically closed. We consider $m\geq 1$ independent modes. Write
\[
  V=\bigotimes_{i=1}^m V_i,\qquad W=\bigotimes_{i=1}^m W_i,\qquad
  W_i=H(V_i)=V_i\oplus V_i^*,\qquad n_i=\dim V_i>0 .
\]
For each $i$ choose $G_i$ independently to be the symplectic group of the hyperbolic alternating pairing or the full orthogonal group of the split quadratic form $q_i(v,\alpha)=\alpha(v)$. Write $G=\prod_i G_i$. The words \emph{admissible subspace} below mean a totally isotropic subspace in a symplectic mode and a totally singular subspace in a quadratic mode. In the latter case the quadratic form must vanish identically on the subspace, including in characteristic two.

Let $j_i$ and $p_i$ denote inclusion and projection for the first summand, and put $j=\bigotimes_i j_i$, $p=\bigotimes_i p_i$. For a nonempty reduced closed $\prod_i\GL(V_i)$-stable subvariety $X\subseteq V$ define
\[
                 Y=\overline{G\,j(X)}\subseteq W
\]
with its reduced structure. Both $X$ and $Y$ are cones. Indeed scalars in one primal mode act on $V$ by all nonzero scalar multiples, and the block lift of that action preserves $j(X)$. If $X$ is an ordinary orbit closure of $x$, the lifted orbit is contained in $G j(x)$. Taking closures and using $G$-stability gives $Y=\overline{G j(x)}$.

\subsection{Exact linear sections and the transfer of relations}

A flattening into $W_i$ views a tensor as a linear map from the dual of the tensor product of the remaining factors. We use the word \emph{columns} for its values on a fixed basis of that dual. Their span is the intrinsic mode support. In each symplectic mode impose vanishing of the pairings of all columns. In each quadratic mode impose vanishing of $q_i$ on the individual columns and of its polar form on each pair of distinct columns. By expansion on an arbitrary linear combination, these equations express admissibility of the entire span. Denote this family of quadrics over all modes by $\mathcal Q$.

\begin{proposition}\label{geo:section}
The maps $j$ and $p$ restrict to morphisms $X\to Y\to X$ with composite the identity. In particular
\[
          p^* I(X)\subseteq I(Y),\qquad j^*I(Y)=I(X).
\]
The intersection of $Y$ with $j(V)$ is $j(X)$ as a scheme. Every point of $Y$ is $G$-conjugate to a point of $j(X)$.
\end{proposition}

\begin{proof}
Stability of $X$ extends to tuples of endomorphisms. For each fixed $x\in X$, the morphism taking a tuple to its action on $x$ maps the dense open subset of invertible tuples into $X$. For $g\in G$ we have
\[
              p g j=\bigotimes_i (p_i g_i j_i).
\]
Thus $p$ maps $G j(X)$ into $X$ and does the same on the closure. Reducedness gives the ideal containment, and restriction along $j$ gives equality because $pj=1$.

Every equation in $\mathcal Q$ vanishes on $G j(X)$, hence on $Y$. We recall why any admissible subspace can be moved into the primal half. Start with a basis of the subspace. Choose a partner for its first vector pairing to one with this vector and to zero with the rest of the basis. In the quadratic case subtract a multiple of the first vector from the partner to make the partner singular. The hyperbolic plane thus formed splits off and the remaining basis vectors lie in its orthogonal complement. Iteration gives paired bases on the part used. The remaining nonsingular even-dimensional complement has a hyperbolic basis over $k$. Indeed in the quadratic case a nonzero singular vector exists in every remaining positive even dimension by algebraic closedness, and the partner construction applies again. Changing paired bases now gives the desired isometry. Use of the full orthogonal group allows either family of maximal singular spaces.

Applying these changes independently places all the supports in their primal halves. A tensor belongs to the product of its supports, as is seen by extending bases in each mode. The transformed tensor therefore belongs to $j(V)$, where the section identity just proved puts it in $j(X)$.
\end{proof}

For a point $v\notin X$, write $\sigma_X(v)$ for the smallest total degree of a polynomial in $I(X)$ nonzero at $v$. Pullback in the two directions proves
\[
                       \sigma_Y(jv)=\sigma_X(v).
\]
More generally for an affine-linear map $\phi$ into $V$ the ideals generated by $\phi^*I(X)$ and $(j\phi)^*I(Y)$ agree. This equality retains multiplicities on nontransverse sections.

There is also a useful global bound in every characteristic. Suppose $\mathcal E$ defines $X$ as a set. Then $Y$ is defined as a set by $\mathcal Q$ and the polynomials
\[
                     f(p g w),\qquad f\in\mathcal E,\quad g\in G .
\]
Indeed a common zero can be moved to the primal halves by the basis argument above. Testing at that group element places the point in $Y$. Thus if $D$ suffices set-theoretically for $X$, then $\max(2,D)$ suffices for $Y$. For bounded degrees we can select a finite spanning subfamily. Restriction gives the opposite bound $D_X^{\rm set}\leq D_Y^{\rm set}$ on the respective least degrees.

\begin{corollary}\label{geo:koszul}
For every homological degree $a$ and internal degree $b$ there is a split injection
\[
 \operatorname{Tor}^{k[V]}_a(k[X],k)_b
 \longrightarrow
 \operatorname{Tor}^{k[W]}_a(k[Y],k)_b .
\]
\end{corollary}
\begin{proof}
Use the Koszul complexes with terms $k[X]\otimes\bigwedge^a V^*$ and $k[Y]\otimes\bigwedge^a W^*$. Apply $p^*$ to the coefficient and exterior factors. The differential deletes one exterior generator and multiplies by the same linear function, with the usual alternating signs. Hence this is a chain map. Applying $j^*$ in both factors gives a chain map in the opposite direction, and their composite on the smaller complex is the identity. Both preserve the grading with exterior generators in internal degree one.
\end{proof}

\subsection{Generating the entire ideal in characteristic zero}
\label{geo:ideal-section}

Here assume $\operatorname{char} k=0$. Let $Q$ be the ideal generated by $\mathcal Q$ and, for every orthogonal mode $i$, all $(n_i+1)$-minors of the flattening into $W_i$. A minor size larger than one of the matrix dimensions contributes no generators. The rank conditions follow set-theoretically from admissibility. The role of the minors in the ideal is to remove alternating tensors with too many slots.

\begin{theorem}\label{geo:ideal}
For every homogeneous generating family $\mathcal F$ of $I(X)$,
\[
           I(Y)=Q+\bigl(g\cdot p^* f\mid f\in\mathcal F,\ g\in G\bigr),
            \qquad (g\cdot h)(w)=h(g^{-1}w).
\]
In particular for $X=V$ the stated ideal $Q$ is radical.
\end{theorem}

We give the tensor-power argument separately so that it can also be applied to several slots carrying the same group in Section~\ref{sec:nullcone}. In $W_i$ use the one-parameter subgroup acting with weight $-1$ on $V_i$ and $+1$ on $V_i^*$. Its action on the space of linear functions has weight $+1$ on $p_i^*V_i^*$. In polynomial degree $d$, call simultaneous weight $(d,\ldots,d)$ the \emph{top weight}. Its space is exactly $p^*k[V]_d$. All other weight spaces restrict to zero on $j(V)$.

\begin{lemma}\label{geo:harmonics}
Let $E=H(A)$, $\dim A=n$, and let $J$ be one of the two isometry groups above. In $(E^*)^{\otimes h}$ quotient by all insertions of the bilinear form in any two slots, with arbitrary tensors on the remaining slots. For an orthogonal group also quotient by the images of antisymmetrization on any $n+1$ slots. The quotient is spanned by the $J$-translates of its weight $h$ subspace.
\end{lemma}

\begin{proof}
The dual of the quotient is the subspace $P$ of $E^{\otimes h}$ killed by every pair contraction and, for an orthogonal group, by the indicated antisymmetrizations. The transpose of an antisymmetrizer is the same signed permutation sum on the dual. In particular $P$ contains $A^{\otimes h}$.

We first verify that the antisymmetrizations also kill $P$ in the symplectic case. Alternation of $n+1$ slots produces an exterior tensor in those slots, with coefficients in the remaining factors. Its contraction by the alternating form is zero, since every pair contraction on the original tensor vanishes. On the exterior algebra let $C$ be contraction by the form and let $L$ be exterior multiplication by the paired bivector. In a Darboux basis $e_a,f_a$ with pairing one in that order, use $L$ given by wedging with $\sum_a e_a\wedge f_a$ and $C=\sum_a\iota_{f_a^*}\iota_{e_a^*}$, where $\iota$ denotes interior multiplication. On exterior degree $b$,
\[
                          [C,L]=(n-b)\,1 .
\]
Each basis pair contributes $1,0,-1$ according as zero, one or two of its vectors occur in a basis monomial. For $Cu=0$ in degree $n+1$, commuting $C$ through $s$ copies of $L$ gives
\[
                        C L^s u=-s^2 L^{s-1}u\quad(s\geq 1).
\]
Taking the first power with $L^s u=0$ rules out $u\ne 0$ in characteristic zero. This proves the required vanishing.

We claim $P$ is spanned by $J A^{\otimes h}$. If that span is proper, choose a nonzero invariant complement to it in $P$. By complete reducibility there is a $J$-equivariant projection onto the complement, zero on the span and extended by zero on an invariant complement of $P$ in the tensor power. This use of complete reducibility includes the full orthogonal group, since one can average an identity-component splitting over the component group.

By the first fundamental theorem for these groups in the Brauer category formulation \cite[Theorems 3.4 and 4.8(1)]{geoLehrerZhang}, the projection is a linear combination of pairing diagrams. In a diagram with equally many inputs and outputs either every strand goes from input to output, giving a permutation up to sign, or some two inputs are contracted. Only the permutation sum acts on $P$. It vanishes on $A^{\otimes h}$. The kernel of the permutation action of $k[\mathfrak S_h]$ on this power is zero for $h\le n$ and otherwise is the two-sided ideal generated by antisymmetrization in $n+1$ positions \cite[Theorem~A.2]{BEG}. The integral statement there passes to $k$ by flat scalar extension in characteristic zero. Since $P$ is stable under permutations, the whole ideal kills $P$. The projection would vanish on its own nonzero image, a contradiction.

Finally any nonzero $J$-submodule of $P$ has a nonzero weight space of weight $-h$. To see this, project equivariantly onto the submodule and use the spanning claim, since $A^{\otimes h}$ has weight $-h$. If the translates of weight $h$ spanned a proper subspace in the quotient dual to $P$, the annihilator of that span in $P$ would be a nonzero submodule missing weight $-h$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geo:ideal}]
Reorder the factors in the $d$-th tensor power of $W^*$ by mode. Passing to the symmetric power means taking coinvariants for simultaneous permutation of the $d$ copies in all modes. Before taking these coinvariants, apply the quotients of Lemma~\ref{geo:harmonics} in each mode with $h=d$. We check that the resulting coinvariants are precisely $(k[W]/Q)_d$.

For a form insertion choose basis covectors in all the remaining slots. In the two affected copies the other modes select two columns of the flattening. The image in the symmetric power is their pairing times the monomial determined by the other $d-2$ copies. Every such product occurs, including self-pairings in orthogonal modes, equal to twice the quadratic values. Likewise an antisymmetrization in one mode expands the determinant on the chosen rows and columns, multiplied by the monomial from the untouched copies. Taking all basis choices gives exactly the degree $d$ multiples of the stated generators. Quotienting and passing to coinvariants therefore gives the asserted space.

The factors in the tensor product each have a spanning set of translates of their highest one-parameter weight spaces. Independent groups give the same property for the simultaneous top weight in the product, hence also in its quotient $(k[W]/Q)_d$. Every $G$-submodule of this quotient is spanned by translates of its own top weight space, by applying an equivariant projection.

The generators of $Q$ vanish on $Y$ by admissibility and the dimension bound for admissible supports. Moreover $Q$ has zero top weight in every degree since it vanishes on all of $j(V)$. Proposition~\ref{geo:section} identifies the top weight in $I(Y)_d$ with $p^*I(X)_d$. Applying the preceding argument to $I(Y)_d/Q_d$ shows this space is spanned by the images of translates of $p^*I(X)_d$. Each such translate belongs to the ideal generated by translates of $p^*\mathcal F$, since pullback and group action both respect multiplication. Conversely these generators vanish on $Y$ by the retraction and $G$-stability. The equality follows in all degrees.
\end{proof}

\begin{corollary}\label{geo:generators}
Suppose $0\ne X\subsetneq V$, where $0$ denotes the origin. Let $D_X,D_Y$ be the largest degrees of minimal homogeneous equations. Then
\[
 D_X\le D_Y\le
 \max\bigl(\{D_X,2\}\cup\{n_i+1\mid G_i\text{ orthogonal}\}\bigr).
\]
In the purely symplectic case $D_Y=D_X$. More precisely, in degrees $d>2$ the symplectic minimal-equation module is obtained by replacing each ordinary irreducible of partitions $(\lambda_i)_i$ by the symplectic irreducible of the same highest weights, keeping its multiplicity. In degree two one adds the space $Q_2$ of column pairings. Here partitions in the ordinary modules refer to the spaces $V_i^*$ of linear functions.
\end{corollary}

\begin{proof}
The lower bound follows by restriction and the upper bound by Theorem~\ref{geo:ideal}. The linear span of $X$ is all of $V$. In fact endomorphisms supported on one basis coordinate in each mode can extract a nonzero entry of a nonzero tensor and place it at any basis element. Hence $D_X\geq 2$. Similarly $Y$ spans $W$, since translates of the primal halves span the respective modes.

For the module assertion use the degree $d$ part of $I(Y)/k[W]_+ I(Y)$, where the subscript $+$ means positive degree. Taking the top weight is exact, and the top weight in a product is attained only when both factors attain their respective tops. Thus the top of this module is identified with the degree $d$ part of $I(X)/k[V]_+I(X)$. In degrees above two every element of $Q_d$ has already been killed in the purely symplectic case. In degree two split off $Q_2$ by complete reducibility, using the absence of linear equations. In either case the remaining module is a subquotient of $(k[W]/Q)_d$ and is generated by its top weight.

We use the highest-weight theory and ordered monomials of \cite{Humphreys}. Choose the positive roots in each symplectic factor so that the parabolic preserving the weight $+1$ half in $W_i^*$ contains the positive Borel. In a highest weight module the negative root operators preserving the highest one-parameter weight are exactly the negative roots of the general-linear Levi subgroup. The other negative roots strictly decrease this weight. By the ordered monomial basis of the enveloping algebra, the top of each irreducible meeting the simultaneous top is generated from its highest weight line by the Levi lowering operators alone. It is the irreducible Levi module with that highest weight, since restriction to the Levi is semisimple and the generating line is a highest weight line. Every irreducible under consideration meets the top by equivariant projection. This gives the multiplicities asserted.
\end{proof}

\subsection{Tangent spaces at all support ranks}
\label{geo:tangent-section}

We return to arbitrary characteristic. Suppose $X$ is irreducible and fix $x\in X$. Let $r_i$ be the generic support dimension in mode $i$, and let $A_i$ be the support at $x$ with $s_i=\dim A_i$. Choose
\[
 V_i=A_i\oplus U_i,\quad R_i=U_i\oplus U_i^*,\quad
 u_i=n_i-s_i,\quad d_i=r_i-s_i .
\]
Here $u_i$ measures the unused ambient space while $d_i$ measures the drop from the generic rank in $X$. The two can differ.

The stabilizer of $x$ contains the independent general-linear groups on the $U_i$. Their scalar subgroups split $T_xX$ according to the subset $D$ of slots in which $U_i$ occurs. In each such slot the span of the invertible maps is the full matrix algebra by density. Applying matrix units to a tangent vector therefore gives
\begin{equation}\label{geo:ordinary-tangent}
 T_xX=\bigoplus_{D\subseteq\{1,\ldots,m\}}
        \left(\bigotimes_{i\in D}U_i\right)\otimes L_D,
 \qquad L_D\subseteq\bigotimes_{i\notin D} A_i .
\end{equation}
We keep the slots in their original order and take $L_D=0$ for zero summands. Write $t_D$ for the dimension of the whole $D$-summand. For $u_i>0$ put $b_i=u_i^{-1}\sum_{D\ni i}t_D$. It is the multiplicity of $U_i$ in the part of $T_xX$ using this complement in slot $i$.

Let $\epsilon_i=1$ in a symplectic mode and $0$ in a quadratic mode. Define
\[
 c_i(a)=\binom a2+\epsilon_i a,\qquad
 h_i(a)=\binom a2+(1-\epsilon_i)a .
\]
For a closed point $z$ of a variety $Z$ define the defect $\delta_Z(z)=\dim T_z Z-\dim\mathcal O_{Z,z}$. It is nonnegative, with equality exactly at a smooth point over $k$.

\begin{theorem}\label{geo:tangent}
To obtain $T_{j(x)}Y$ replace $U_i$ by $R_i$ in \eqref{geo:ordinary-tangent} and add a direct summand for each $i$ consisting of the variations of $x$ by a map $A_i\to A_i^*$ applied in that slot. This map ranges over symmetric matrices in a symplectic mode and alternating matrices in a quadratic mode. In particular
\begin{align}
 \dim T_{j(x)}Y &= \sum_D 2^{|D|}t_D+\sum_i c_i(s_i), \label{geo:tangdim}\\
 \delta_Y(jx) &= \delta_X(x)+\sum_{u_i>0} u_i(b_i-r_i)+\sum_i h_i(d_i)
       \notag\\
 &\hspace{18mm}+\sum_{|D|\geq2}(2^{|D|}-1-|D|)t_D .\label{geo:defect}
\end{align}
All summands on the right of \eqref{geo:defect} are nonnegative. Their joint vanishing is a smoothness criterion covering every orbit of $Y$.
\end{theorem}

\begin{proof}
Fix a mode $i$ and a basis $e_1,\ldots,e_{s_i}$ of $A_i$. In this mode write
\[
                  x=\sum_a e_a\otimes z_a .
\]
The vectors $z_a$ in the remaining modes are independent by definition of the support. Identify $x$ with its image under $j$ during the tangent calculation. Let the projection of a tangent vector into the $A_i^*$ slot be $\sum_a e_a^*\otimes w_a$, allowing the other slots of the $w_a$ to use all of their doubled spaces.

For an alternating pairing, differentiation of the pairings between arbitrary columns gives $\sum_a z_a\wedge w_a=0$. Extend the $z_a$ to a basis of the product of the other spaces. Coefficients using a basis vector outside their span show that $w_a=\sum_b h_{ab}z_b$. The remaining coefficients say $h_{ab}=h_{ba}$. For a quadratic mode, differentiating $q_i$ on every linear combination of columns gives $\sum_a z_aw_a=0$ in the symmetric algebra of the remaining tensor space. This time $w_a=\sum_b h_{ab}z_b$ with $h_{ab}=-h_{ba}$ and $h_{aa}=0$. The diagonal equations survive in characteristic two because we differentiated the quadratic form itself.

All these variations occur. In the decomposition $W_i=A_i\oplus A_i^*\oplus R_i$ use the shear
\[
                  (a,\alpha,r)\longmapsto(a,\alpha+t h a,r).
\]
It preserves the alternating pairing when $h$ is symmetric and preserves $q_i$ when $h$ is alternating. Its derivative gives the specified vector. Independence of the $z_a$ makes this a space of dimension $c_i(s_i)$. Each shear uses only primal support vectors in all other slots. Thus the shear contributions for different modes are independent and subtraction leaves a vector in $\bigotimes_i(A_i\oplus R_i)$.

In any subset of the modes interchange $U_i$ and $U_i^*$ by paired bases, inserting a minus sign on one side in the symplectic case. The resulting group element fixes $x$. After each such interchange apply $p$, obtaining a vector of $T_xX$ by Proposition~\ref{geo:section}. In its $D$-summand this tests precisely the component with the selected choice of $U_i$ or $U_i^*$ for each $i\in D$. The other choices project to zero. Varying the subset tests every component, so the residual vector lies in the asserted sum with factors $R_i$. Conversely all these components occur by applying the interchanges to $j(T_xX)$. This proves \eqref{geo:tangdim} without requiring the characteristic-zero ideal calculation.

We compute the difference of local dimensions. The locus of simultaneous generic ranks is open and dense in $X$. Its image under $j$ has the same ranks and no higher ranks occur in $Y$, by closedness of the rank bounds. Over this open locus the supports give morphisms to products of Grassmannians, using the maximal nonvanishing minors of the flattenings as local coordinates for the image spaces. The bases are the ordinary Grassmannians for $X$ and their admissible counterparts in the doubled spaces for $Y$. These maps are onto by transitivity. Their fibers have the same dimension. Indeed, move the support planes to fixed primal $r_i$-planes in each mode. The tensors with these precise supports agree by the section identity. The dimension theorem for fibers now applies on these strata. To see equidimensionality for $Y$, take the closure of the saturation of $j(X)$ by the identity component of $G$. It is irreducible and finitely many translates of it cover $Y$. All have equal dimension and meet the generic-rank locus. In particular the local dimension at every closed point of $Y$ equals its global dimension.

An ordinary $r_i$-plane varies in dimension $r_i(n_i-r_i)$. For the doubled space split off the plane and its paired opposite. On a graph chart write the other coordinates as a map into the nonsingular complement of dimension $2(n_i-r_i)$ and a map to the paired opposite. The first map is arbitrary. For the second, admissibility prescribes the difference of the two off-diagonal entries of each pair in the symplectic case. In the quadratic case it prescribes the sum for each pair and also each diagonal entry. These prescriptions use the fixed pairings or quadratic values of the first map. They leave $c_i(r_i)$ coordinates free, in every characteristic. Consequently
\[
              \dim Y-\dim X=\sum_i\bigl(n_i r_i-h_i(r_i)\bigr).
\]
Subtracting dimensions from \eqref{geo:tangdim} gives \eqref{geo:defect}, using $\sum_D |D|t_D=\sum_{u_i>0}u_i b_i$ and
$c_i(s_i)-n_i r_i+h_i(r_i)=-u_i r_i+h_i(d_i)$.

It remains to verify $b_i\ge r_i$ whenever $u_i>0$. For $z$ of generic ranks write $B(z)$ for the row space of the $i$-flattening inside the product of the other primal modes. Write $\pi_i$ for projection onto $A_i$ along $U_i$, acting in mode $i$. Varying the endomorphism $\pi_i+t M$ on $z$ for arbitrary $M\colon V_i\to U_i$ shows
\[
                         U_i\otimes B(z)\subseteq T_{\pi_i z}X .
\]
Take the closure of the graph of $z\mapsto B(z)$ in the product of $X$ with the Grassmannian of $r_i$-planes. Projectivity supplies a plane $B$ over $x$. The displayed containment is a closed condition on the graph, since on each frame chart it is vanishing of the differentials of defining equations at $\pi_i z$ on the indicated vectors. As $\pi_i x=x$, we get $U_i\otimes B\subseteq T_xX$. Its dimension is $u_i r_i$. This proves the required inequality and finishes the proof.
\end{proof}

\subsection{The first singular rank drop}
\label{geo:transition}

Equation~\eqref{geo:defect} forces singularity after a drop of two in any mode, or a drop of one in a quadratic mode. The difference between the two thresholds occurs already in an ordinary unit tensor orbit closure.

\begin{example}\label{geo:example}
In format $r\times r\times r$ let $X$ be the reduced border-rank-at-most-$r$ locus, the closure of all sums of $r$ decomposable tensors. Consider
\[
               x=\sum_{a=1}^r v_a\otimes e_a\otimes f_a
\]
where the $e_a$ and $f_a$ are bases and the $v_a$ are nonzero pairwise nonproportional vectors spanning dimension $s\geq 2$. Then $x$ is smooth on $X$ and
\[
 \delta_Y(jx)=
 \begin{cases}
    \binom{r-s}{2}   &\text{for a symplectic first mode},\\[2pt]
    \binom{r-s+1}{2} &\text{for a quadratic first mode}.
 \end{cases}
\]
\end{example}

\begin{proof}
Choose a complement to the span of the $v_a$. Choose two linear forms $\lambda,\mu$ vanishing on this complement with $\lambda(v_a)\ne0$ and all ratios $\mu(v_a)/\lambda(v_a)$ distinct. Existence follows by avoiding finitely many proper hyperplanes, first for $\lambda$ and then for $\mu$. Complete them to a dual basis respecting the splitting. For slice matrices $M_\nu$ consider the open locus where $M_\lambda$ is invertible and $B=M_\mu M_\lambda^{-1}$ has distinct eigenvalues. Our point lies in it.

On this open set membership in $X$ is equivalent to commutation of each remaining $M_\nu M_\lambda^{-1}$ with $B$. Indeed in an actual sum of $r$ terms, invertibility of $M_\lambda$ forces the other two lists of vectors to be bases and the $\lambda$-coefficients to be nonzero. All the normalized slices are then simultaneously diagonalizable. The commutation equations extend by density. Conversely, in an eigenbasis for $B$ every commuting matrix is diagonal. Undoing the normalization exhibits the tensor as a sum of $r$ terms.

Each commuting matrix is uniquely a polynomial of degree below $r$ in $B$, by interpolation on the distinct eigenvalues. The coefficients are regular on charts obtained by inverting full minors of the list $1,B,\ldots,B^{r-1}$ viewed as vectors. The reduced open locus is therefore a vector bundle over the open set of pairs $(M_\lambda,B)$. It is smooth. Each extra slice dual to the unused complement has exactly $r$ free tangent coordinates. The other two supports are full, and all three generic ranks are $r$. Thus $b_1=r$ if $s<r$, with no summands using two complements. The result follows from Theorem~\ref{geo:tangent}.
\end{proof}

\section{Universal affine sections of a single orbit closure in the nullcone}
\label{sec:nullcone}

The nullcone consists here of tensors whose orbit closures contain zero. All positive-degree homogeneous invariants vanish at every such tensor. We will exhibit within it one orbit closure for each size whose own defining equations must have exponentially large degree. Even the schemes obtained by restricting its equations to affine spaces can be arbitrary. The result holds with three independent groups and with a single group acting on one ordered cubic tensor.

\subsection{The independent and diagonal actions}

Work over an algebraically closed field $k$ of arbitrary characteristic. Write $B_r(F_1,F_2,F_3)$ for the reduced border-rank-at-most-$r$ locus in $F_1\otimes F_2\otimes F_3$. It is the reduced closure of the image of
\begin{equation}\label{geo:param}
          ((v_{ia})_{a=1}^r)_{i=1}^3
          \longmapsto \sum_{a=1}^r v_{1a}\otimes v_{2a}\otimes v_{3a}.
\end{equation}
Any three linear maps between the factors send this locus into the corresponding target locus. This follows on the image and then by continuity. In particular the inclusion of smaller factors as summands, with the associated projections, identifies the smaller locus as an exact scheme section of the larger one. The pullbacks of ideals work as in Proposition~\ref{geo:section}.

Take three $r$-dimensional spaces $E_i$ with bases $(e_{ia})_{a=1}^r$. Put
\[
        u_r=\sum_{a=1}^r e_{1a}\otimes e_{2a}\otimes e_{3a},
        \qquad L=E_1\oplus E_2\oplus E_3 .
\]
We use two embeddings of this tensor.
\begin{enumerate}
\item In $\bigotimes_i H(E_i)$ take the orbit closure $Y_r$ under the product of three independently chosen hyperbolic isometry groups, as in Section~\ref{sec:geometry}.
\item In $H(L)^{\otimes3}$ take the orbit closure $Z_r$ under the diagonal action of one hyperbolic isometry group of $H(L)$, either symplectic or full split orthogonal. Slot $i$ of the original tensor lies in the summand $E_i$ of $L$. The new tensor is ordered. No symmetrization is performed.
\end{enumerate}
Both closures carry their reduced structures. In either ambient tensor space write $B_r^{\rm amb}$ for its ordinary border-rank locus as defined by \eqref{geo:param}.

\begin{proposition}\label{geo:null-description}
As sets, $Y_r$ and $Z_r$ are obtained from their respective $B_r^{\rm amb}$ by imposing the following conditions.
\begin{enumerate}
\item For $Y_r$, each support is admissible in its mode.
\item For $Z_r$, the sum of all three supports in $H(L)$ is admissible.
\end{enumerate}
Every point of either closure belongs to the nullcone. For $r\geq 5$, in both cases the coordinate inclusion of $k^5\otimes k^r\otimes k^r$ using the first five vectors of $E_1$ pulls back the defining ideal to exactly $I(B_r(k^5,k^r,k^r))$.
\end{proposition}

\begin{proof}
For the independent action, the ordinary orbit closure of $u_r$ in $\bigotimes_i E_i$ is $B_r(E_1,E_2,E_3)$. In \eqref{geo:param} triples of bases are dense among triples of lists of length $r$. The orbit of such bases lifts by the hyperbolic block maps. The first assertion follows by moving admissible supports into primal halves and projecting, as in Proposition~\ref{geo:section}.

For the diagonal action, arrange the three flattenings as a horizontal concatenation with target $H(L)$. The column equations for this matrix include pairings between different slots. They vanish on the orbit, hence on $Z_r$. Also $Z_r\subseteq B_r^{\rm amb}$. Conversely, if a tensor of ambient border rank at most $r$ has admissible combined support, one isometry places it inside $L$. The resulting tensor lies in $L^{\otimes3}$ and has border rank at most $r$ there by projection. In \eqref{geo:param} with $F_i=L$ the $3r$ vectors together generically form a basis of $L$. Every such basis is obtained from the displayed basis of the three summands by one change in $\GL(L)$. Its hyperbolic lift acts simultaneously in all three slots. Taking the closure gives the entire locus $B_r(L,L,L)$, as required.

After these moves to primal halves, scaling a primal half by $t$ and its dual by $t^{-1}$ multiplies the tensor by $t$ in the first construction if one mode is scaled, and by $t^3$ in the second construction. The limit is zero. In particular each of the two constructions has a fixed one-parameter subgroup contracting the entire linear space used for the section.

In the first construction project each slot to $E_i$. In the second project from $H(L)$ to $L$ and then in slot $i$ to $E_i$. Further project the first mode to its first five coordinates. In either case the larger closure maps into the five-slice locus by functoriality of border rank. Conversely the latter locus embeds in the larger closure by the descriptions just proved. Since the projections split the inclusions, the ideal pullbacks are exact.
\end{proof}

\subsection{Degree, multiplicities and arbitrary circuit ideals}

For a closed subset $C$ of an affine space write $d_{\rm set}(C)$ for the least integer $D$ such that some family of polynomials of degree at most $D$ has common zero set $C$.

\begin{theorem}\label{geo:universal}
With $C_r$ denoting either $Y_r$ or $Z_r$ we have, in every characteristic,
\[
                        d_{\rm set}(C_r)=\exp(\Theta(r^2)).
\]
If a division-free arithmetic circuit of size $s$, counting inputs, gates, wires and outputs, represents a list $f_1,\ldots,f_\ell$ in $k[x_1,\ldots,x_a]$, there is an affine-linear embedding $\Phi$ of $\mathbb A^a$ into the ambient tensor space for $r=O(s+1)$ with
\[
                       \Phi^* I(C_r)=(f_1,\ldots,f_\ell)
\]
as ideals. Its image lies in a fixed linear subspace contracted to zero. In particular every affine scheme of finite type over $k$ occurs as such a section.

At the sizes of the five-slice pencil construction there are parallel lines meeting $C_r$ in a single point of length $B$ and in $B$ distinct simple points, respectively, for $B=\exp(\Omega(r^2))$. At a suitable point every family of polynomial local ideal generators contains $\exp(\Omega(r^4))$ linearly independent members of degree at least $\exp(\Omega(r^2))$.
\end{theorem}

\begin{proof}
The geometric input in format $5\times r\times r$ is \cite[Theorems 1.1--1.3]{FiveSlices}. Theorem 1.1 there gives a pencil meeting the five-slice locus in $\exp(\Omega(r^2))$ distinct points and missing other points. A polynomial family defining $C_r$ restricts to a family defining that intersection on the embedded line. At least one restriction is nonzero and it must vanish at every one of the specified points, giving the lower bound.

For the upper bound, a polynomial map of degree at most three from affine $N$-space has image closure of degree at most $3^N$. Here is a direct degree argument that does not require separability of the parametrization. If the image closure has dimension $b$, a general affine linear section of codimension $b$ meets it in as many distinct points as its degree. The points lie in a dense open contained in the image on which all fibers have dimension $N-b$. Indeed one may avoid any prescribed smaller closed subset and take transverse sections on the smooth locus, using the full linear system of hyperplanes. Intersect the parameter space with a general affine plane of dimension $b$. It meets each of these finitely many fibers in a finite nonempty set, by taking projective closures and avoiding their parts at infinity. On the plane the preimage of the chosen section is defined by $b$ equations of degree at most three. The affine B\'ezout bound gives at most $3^b$ points, which suffices.

For \eqref{geo:param} the parameter count is $6r^2$ in the ambient space for $Y_r$ and $18r^2$ in the one for $Z_r$. The resulting irreducible cone $B_r^{\rm amb}$, when proper, admits a homogeneous separator of degree at most its degree at each exterior point by \cite[Lemma 7.2]{FiveSlices}. Taking a basis of the span of these equations gives a set-theoretic description with this bound. If the locus is the full space we need no such equations. The remaining conditions in Proposition~\ref{geo:null-description} are quadratic. This gives the matching upper exponent.

For the scheme assertion compose the affine embedding of \cite[Theorem 1.2]{FiveSlices} with the linear inclusion of Proposition~\ref{geo:null-description}, increasing $r$ to at least five by the padding allowed in that theorem. Pullback first gives the five-slice ideal and then the specified output ideal, without a radical at either step. This proves the assertion also for nonreduced schemes. A finite presentation of any affine scheme of finite type supplies a list of polynomials, each represented by a finite division-free circuit.

The parallel lines of \cite[Theorem 1.3]{FiveSlices} retain their full intersection ideals by the same composition. For the local assertion take the point in that theorem and its embedded image. Restriction to the five-slice space is surjective on the ambient local rings at the two points and maps the larger defining ideal onto the smaller one. Thus a family of polynomial generators after localization restricts to such a family downstairs. Apply the lower bound of the same theorem and lift the selected members of the family. Independence survives because a linear dependence would restrict to one downstairs. Their degrees can only increase under this lift.
\end{proof}

These lower bounds concern equations of one specified orbit closure. The positive-degree homogeneous invariants agree with their values at zero throughout the closure. Two tensors in it always have intersecting orbit closures. The equations above test whether a given tensor belongs to the closure of a specified orbit. The section also has consequences for relations among equations. The linear inclusions and projections of Proposition~\ref{geo:null-description} give the split injections of Corollary~\ref{geo:koszul} from the five-slice locus for both actions.

\subsection{The ideal for the diagonal action}

In characteristic zero one can describe the ideal of the diagonal orbit closure using the ordinary border-rank ideal and equations in degrees one and two. Let $\mathcal Q_{\rm sum}$ denote the column quadrics on the concatenated flattenings. Let $\mathcal L$ be the linear equations obtained by contracting any two of the three slots using the bilinear form, then applying any linear function to the third. For a quadratic group use its polar pairing.

\begin{theorem}\label{geo:diagonal-ideal}
Over an algebraically closed field of characteristic zero the following are equalities of ideals in the respective ambient polynomial rings,
\begin{align*}
 I(Y_r)&= I(B_r^{\rm amb})+(\mathcal Q),\\
 I(Z_r)&= I(B_r^{\rm amb})+(\mathcal Q_{\rm sum})+(\mathcal L).
\end{align*}
In particular both sums are radical. With only symplectic groups the corresponding ideals are prime.
\end{theorem}

\begin{proof}
For $Y_r$, apply Theorem~\ref{geo:ideal} to $B_r(E_1,E_2,E_3)$. Every translate of a projected ordinary equation vanishes on $B_r^{\rm amb}$ by functoriality. The additional orthogonal minors vanish there as well since every support has dimension at most $r$ on this locus. The reverse containment follows from Proposition~\ref{geo:null-description}.

For $Z_r$ put $F=H(L)$. In degree $d$ we take coinvariants of $(F^*)^{\otimes 3d}$ for permutations of the $d$ ordered triples. Apply Lemma~\ref{geo:harmonics} with $h=3d$ before passing to these coinvariants. An inserted pairing in slots of different triples gives a column pairing on the concatenated matrix times a monomial. The two positions in their respective triples can be different. An insertion within a single triple gives instead a member of $\mathcal L$ times a monomial. These contractions vanish because any tensor in $Z_r$ lies in the tensor cube of an admissible space. The distinction between the two kinds of insertion accounts for the linear equations in the formula.

In an orthogonal mode the lemma also quotients by images of alternation in $3r+1$ positions. After passing to polynomials every such image belongs to $I(B_r^{\rm amb})$. Indeed on an actual sum of $r$ decomposable tensors all $3r$ factor vectors together span a space of dimension at most $3r$. Evaluating the alternating expression on the $d$ copies of the sum gives zero term by term after multilinear expansion. Vanishing extends to the closure.

For clarity, let $J_d$ be the image in degree $d$ of all the subspaces just removed from the tensor power. We have
\[
        J_d\subseteq
        \bigl(I(B_r^{\rm amb})+(\mathcal Q_{\rm sum})+(\mathcal L)\bigr)_d
        \subseteq I(Z_r)_d.
\]
By the lemma the quotient of the degree $d$ polynomial space by $J_d$ is generated under the single group by its weight $3d$ space. This property passes to $I(Z_r)_d/J_d$ by complete reducibility. Weight $3d$ consists of functions pulled back from $L^{\otimes 3}$ by primal projection in every slot. The ones vanishing on $Z_r$ are precisely the pullbacks of equations of $B_r(L,L,L)$ by the description in Proposition~\ref{geo:null-description}. They and all their translates vanish on the ambient ordinary border-rank locus. Thus the two inclusions above give equality between the middle and right spaces. This proves the second formula. Primality in the symplectic cases follows because the acting groups are connected, so their orbit closures are irreducible.
\end{proof}

\subsection{Identifying groups preserves the least maximum depth}
\label{geo:diagonal-depth}

One can identify the three acting groups without changing the best common pole bound on a specified degeneration. This statement holds over any field. Here the dimensions of the $E_i$ can be different. Use $L=\bigoplus_{i=1}^3 E_i$ and let
\[
     \iota\colon E_1\otimes E_2\otimes E_3\longrightarrow H(L)^{\otimes 3}
\]
be the ordered inclusion into the respective summands of the primal half.

\begin{proposition}\label{geo:depth}
For $x,y\in E_1\otimes E_2\otimes E_3$, the least maximum depth of a witness from $x$ to $y$ under the independent general-linear groups equals the least depth from $\iota(x)$ to $\iota(y)$ for a single symplectic or full split orthogonal group acting diagonally. We use the depth convention of Section~\ref{sec:depth}, allowing $+\infty$.
\end{proposition}

\begin{proof}
For a tuple $(g_i)$ take the direct sum $g=\bigoplus_i g_i$ on $L$ and then the lift $\diag(g,g^{-T})$ on $H(L)$. Both the lifted map and its inverse obey the maximum of the individual pole bounds.

Conversely put $K=k((t))$, $\mathcal O=k[[t]]$ and let $u$ be a common witness of depth at most $b$. For each $i$ form the lattice
\[
                  M_i=u((E_i)_K)\cap H(L)_{\mathcal O} .
\]
It is saturated in a finite free module over a discrete valuation ring, hence a direct summand of rank $\dim E_i$. The transformed tensor is integral and belongs generically to the tensor product of the three moving subspaces. Splitting the ambient lattice separately in the three slots shows that the tensor already lies in $\bigotimes_i M_i$. Its reduction is $\iota(y)$. Consequently the support of $y$ in slot $i$ lies in $\overline M_i\cap E_i$, where the bar denotes reduction inside $H(L)$.

Choose an $\mathcal O$-linear isomorphism $F_i\colon M_i\to (E_i)_{\mathcal O}$ whose reduction fixes this intersection pointwise. To do so, extend a basis of the intersection to bases of the two residue spaces and lift the bases. Put $g_i=(F_i)_K u|_{(E_i)_K}$. These maps carry $x$ to an integral tensor reducing to $y$ because the reductions of the $F_i$ fix the corresponding supports. Moreover $t^b u$ sends $(E_i)_{\mathcal O}$ into $M_i$, while $t^b u^{-1}$ sends $M_i$ into $(E_i)_{\mathcal O}$ by integrality and generic membership. Composing with $F_i$ and $F_i^{-1}$ proves both bounds on $g_i$. This recovers independent witnesses of depth at most $b$ over the original field and parameter.
\end{proof}

Together with Theorem~\ref{thm:depth}, this identifies the least maximum depth for the ordinary independent action, its independent hyperbolic lifts and the single diagonal action on the ordered inclusion. The last comparison controls a common bound. A single acting group does not specify three separate bounds.

\section{Cubic recovery and algebraic proofs}\label{sec:cert}

For algebraic proofs the block lift has a special feature. With
inverse matrices named separately it is a substitution by variables
and zeros. Recovery in the opposite direction calls for more care.
The residue-field choices in Section~\ref{sec:transport} depend on
the proposed witness. In a proof by polynomial substitution we
need formulas fixed before seeing any values for the variables.

We give cubic formulas for a fixed input pair, including arbitrary
deficiencies in the supports. We cancel a matrix using a specified
inverse and a specified side of an inverse equation. The cost of
interchanging sides in algebraic proofs can be substantial, as
shown by Galesi, Grochow, Pitassi and She~\cite{GGPS}.

\subsection{Equations and degree}

Use Polynomial Calculus over a field \(k\) in the sense of Clegg,
Edmonds and Impagliazzo~\cite{CEI}. Lines are polynomials understood
to be zero. One may take an input equation, take a linear combination
of earlier lines or multiply a line by one variable. A refutation
ends in \(1\). Degree is the maximum total degree of a line after
collecting terms. Sparse size counts monomial occurrences over all
lines. We use no additional rules for taking radicals or inverting
matrices.

For ordinary transport introduce independent matrices of variables
\(g_i,z_i\) with equations
\[
            g_i z_i-I=0,\qquad z_i g_i-I=0.
\]
Each tensor equation applies \(g_i\) on a primal slot and \(z_i^T\)
on a dual slot. For padded transport introduce \(M_i,N_i\) with
both inverse equations. Use \(M_i\) in every slot. In the
symplectic case impose the entries of
\(M_i^T J_i M_i-J_i=0\). In the quadratic case impose the
coefficients of the polynomial identity
\(q_i(M_i v)-q_i(v)=0\) in the auxiliary vector \(v\), including
the square coefficients. These imply the bilinear polar equations
by linear combination, also in characteristic two. If
\(k=\mathbb F_q\) we shall separately allow the equations
\(s^q-s=0\) on every scalar variable on both sides. Without them
a refutation precludes solutions over the algebraic closure.

Write \(d_{\rm ord},d_{\rm pad}\) for the least refutation degrees,
with value \(+\infty\) if there is no refutation. Let \(w\ge1\)
bound the word lengths. For each name the \emph{support data} are
the dimensions of the total primal and dual supports \(P,Q\)
and the rank of evaluation \(P\times Q\to k\).

\begin{theorem}\label{thm:pc}
For all record pairs one has \(d_{\rm ord}\le d_{\rm pad}\).
If the support data agree at both ends for every name, then
\begin{equation}\label{eq:pccost}
 d_{\rm pad}\le \max\{3d_{\rm ord},2w,6\}.
\end{equation}
With field equations over \(\mathbb F_q\) the lower inequality
continues to hold, and one may add \(3q\) to the entries
inside the maximum in \eqref{eq:pccost}.
\end{theorem}

The proof gives a map of transporter schemes over \(k\) in the
case of matching data. Its entries and the entries of its inverse
matrices have degree at most three in the padded variables. It
recovers the action on every occupied slot. It can choose new
values on unused directions.

\begin{lemma}[Substitution by the lift]\label{lem:pclift}
The lower inequality of Theorem~\ref{thm:pc} holds without any
hypothesis on the supports. A sparse refutation on the padded side
translates with at most a constant factor in sparse size.
\end{lemma}

\begin{proof}
Substitute
\[
 M_i=\diag(g_i,z_i^T),\qquad
 N_i=\diag(z_i,g_i^T).
\]
The inverse equations become ordinary inverse equations or zero.
In the alternating equations the upper right block becomes
\((z_i g_i)^T-I\) and the lower left gives the negative transpose.
In the quadratic case the transformed cross term is
\(\alpha^T z_i g_i v\). The square and same-half coefficients of
the difference vanish and the cross coefficients are the entries
of \(z_i g_i-I\). Projected action equations either vanish or are
ordinary action equations. The image of each field equation is
a field equation or zero. Thus a substituted nonzero axiom takes
at most the axiom and a sign change. Each remaining step uses a
linear combination or a variable multiplication, with zero lines
discarded. Since substitution can only identify monomials or
kill them, both claims follow.
\end{proof}

\subsection{Extracting linear support equations}

We track the degree of a derived identity separately from the
largest degree used to obtain it. After deriving a linear identity
at cost \(D\) we may multiply it by a polynomial of degree \(a\)
at total cost at most \(\max(D,1+a)\). Expand the multiplier into
monomials and use successive variable multiplications. The same
observation with \(1\) replaced by \(r\) applies to a derived
identity of degree \(r\).

\begin{lemma}\label{lem:pcsupport}
For one name let \(P,Q\) and \(P',Q'\) denote the two pairs of
supports in the original spaces. Inside the padded halves write
\(f:P\to P'\), \(h:Q\to Q'\) for the blocks of \(M\) and
\(f':P'\to P\), \(h':Q'\to Q\) for the blocks of \(N\), in
fixed adapted coordinates. The following statements have
entrywise derivations of degree at most \(\max(2w,4)\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item The components outside each specified target support on
these columns vanish, in both directions.
\item Each forward block and its reverse are two-sided inverses
on the indicated spaces.
\item The two forward restrictions preserve evaluation, and the
two reverse restrictions do also.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a tensor of positive length \(a\) and one slot.
Write the corresponding padded flattenings as \(T,T'\).
Let \(K\) be the tensor product of the other \(a-1\) forward
maps and \(\widetilde K\) the tensor product of their named
inverses. From \(MTK^T=T'\), multiply on the right by
\(\widetilde K^T\). The cancellation uses
\[
 \bigotimes_{j=1}^b B_j-I
   =\sum_{i=1}^b
       B_1\otimes\cdots\otimes B_{i-1}\otimes(B_i-I)
           \otimes I\otimes\cdots\otimes I ,
\]
with \(B_i\) the corresponding product of inverse and forward
variables. Thus \(MT=T'\widetilde K^T\) costs at most \(2a-1\)
for \(a>1\), and is the action equation for \(a=1\).
Applying all \(a\) inverses to the initial equation and using
the same cancellation gives the reverse action at cost \(2a\).
The reverse action line itself has degree at most \(a\), so
recovering the reverse slot equations costs at most \(2a\)
overall. The operations use no independence between occurrences
of a name.

Apply a fixed functional annihilating the relevant target
support. The entire right side disappears. Taking linear
combinations of columns over all occurrences gives (i) for
any chosen basis of each support. The restrictions of the inverse
equations give (ii) by eliminating the zero components using
multiples of the linear lines by entries of \(M,N\).

Let \(J\) be the matrix of the alternating or polar form.
Restrict \(M^TJM=J\) to the two supports, eliminating
the same zero components, to get (iii) in the forward direction.
For the converse multiply the matrix equation by \(N^T,N\) on the
two sides and use \(MN=I\). This has degree at most four. Restrict
to the target supports. This proves all three assertions.
\end{proof}

When the support dimensions differ, a two-sided inverse between
rectangles is an obstruction to a solution. It does not follow
that there is a low-degree proof of that obstruction. We keep the
matching hypothesis in the reverse simulation for this reason.

\subsection{The cubic formulas}

Suppose the support data match. Work independently in source and
target coordinates for a name, in each case using
\[
 V=U\oplus A\oplus B\oplus D,\qquad
 P=U\oplus A,\qquad Q=U^*\oplus B^*.
\]
Here the starred summands refer to the dual splitting.
To construct it, take bases of the two supports exhibiting their
evaluation as an identity block plus zero. Split off the perfectly
paired coordinates. In the remaining primal space the radical of
the first support is killed by all covectors of the second.
Choose vectors dual to a basis of those covectors and complete
the remaining kernel. This gives the indicated four summands.
The same sizes occur at the other end. These constant
bases only require linear combinations of equations and linear
coordinate substitutions, which preserve degree bounds by
distributivity.

The radical columns of \(f\) map to the radical at the other
end. To see the cost, for \(a\in A\) and \(q'\in Q'\) use
\[
     \langle fa,q'\rangle
       =\langle fa,hh'q'\rangle
       =\langle a,h'q'\rangle=0 .
\]
These are consequences of the lines of Lemma~\ref{lem:pcsupport}
multiplied by at most one linear factor. Interchanging the supports
and reversing the direction proves all four radical conditions.
We can therefore use the triangular blocks
\[
 f=\begin{pmatrix}X&0\\Y&K\end{pmatrix},
 \qquad h=\begin{pmatrix}H&0\\J_0&N_0\end{pmatrix}.
\]
The equalities here mean that the discarded entries are derived
linear zeros. Let \(S\) be the lower diagonal block of \(f'\) and
\(R\) the transpose of the lower diagonal block of \(h'\). Put
\[
              W=H^T,\qquad T=J_0^T,\qquad B_0=N_0^T .
\]
All of \(X,Y,K,W,T,B_0,S,R\) are linear forms. They satisfy
\begin{equation}\label{eq:diagpc}
    WX=XW=I,\qquad SK=KS=I,\qquad RB_0=B_0R=I .
\end{equation}
Indeed \(WX=I\) is evaluation preservation. If \(X'\) is
the upper diagonal block of \(f'\), then \(XX'=X'X=I\)
from the two triangular products. Comparing \(W(XX')\) to
\((WX)X'\) gives \(W=X'\), and hence \(XW=I\).
The other identities follow directly from triangular
multiplication. The derivation so far costs at most
\(\max(2w,4)\).

Use the following matrices for \(g,z\), respectively, where
empty blocks are allowed.
\begin{equation}\label{eq:pcformula}
 G=\begin{pmatrix}
   X&0&-XTR&0\\
   Y&K&-YTR&0\\
   0&0&R&0\\
   0&0&0&I
 \end{pmatrix},
 \qquad
 Z=\begin{pmatrix}
   W&0&T&0\\
   -SYW&S&0&0\\
   0&0&B_0&0\\
   0&0&0&I
 \end{pmatrix}.
\end{equation}
The first two column blocks of \(G\) realize \(f\), and column
blocks one and three of \(Z^T\) realize \(h\). These columns are
linear. The higher-degree terms occur on the other columns.

Here is the inverse check. Suppress the last identity
block. The two products have the following errors.
\begin{align*}
 GZ-I&=\begin{pmatrix}
 XW-I&0&XT(I-RB_0)\\
 (I-KS)YW&KS-I&YT(I-RB_0)\\
 0&0&RB_0-I
 \end{pmatrix},\\[3pt]
 ZG-I&=\begin{pmatrix}
 WX-I&0&(I-WX)TR\\
 SY(I-WX)&SK-I&SY(WX-I)TR\\
 0&0&B_0R-I
 \end{pmatrix}.
\end{align*}
Each entry is a sum of multiples of \eqref{eq:diagpc}
of degree at most six. In particular these are identities in
the padded coordinate ring without reduction modulo its nilradical.
For any commutative \(k\)-algebra, evaluating the matrices at
a padded transporter produces mutually inverse matrices with
the prescribed restrictions. Expanding the original tensors in
support bases proves that they transport the original record.
This establishes the scheme map as well as its cubic bound.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:pc}]
In a substituted ordinary action equation expand the source
tensor in the fixed support bases. The columns used in each slot
of \(G\) or \(Z^T\) in \eqref{eq:pcformula} are linear and agree
with the matching columns of \(M\) followed by projection, modulo
the derived linear zeros. Replace them one at a time in the
product. At most \(w-1\) extra linear factors multiply a zero
column entry, and the final equation is a projection of the padded
action equation. Thus the action axioms cost at most
\(\max(2w,4)\). The inverse axioms cost at most
\(\max(2w,6)\) by the previous calculation.

A substitution into any line of degree \(b\) has degree at most
\(3b\). To simulate a multiplication step on a nonzero polynomial
of degree \(b\), distribute the substituting polynomial into
monomials and use at most three variable multiplications per
monomial. The cost is at most \(3(b+1)\), as needed since
multiplication by a variable raised the original degree by one.
Linear combinations are preserved.

Over \(\mathbb F_q\), if field equations are available, each
substituted field equation is \(F^q-F\) with \(\deg F\le3\).
Expand \(F\) into monomials over the ground field. Frobenius
additivity reduces the task to a product of at most three
variables, allowing repetitions. Telescope the difference between
the product of their \(q\)-th powers and the product of the
variables. Each term uses one field equation and has degree at
most \(3q\). This proves the additional bound and finishes the
proof.
\end{proof}

\subsection{Hard instances on one isotropic slice}

The asymmetry in Theorem~\ref{thm:pc} lets one import lower
bounds even for pairs which fail the matching hypothesis.
For \(h\le n\) let \(A_h=\diag(I_h,0_{n-h})\), regarded as
a two-tensor in standard coordinates.

\begin{corollary}\label{cor:pchard}
Fix a positive characteristic \(p\). For every sufficiently
large \(n\) let \(u\) be the largest power of \(p\) with \(7u\le n\).
In the three hyperbolic spaces of dimension \(2n\) take
\[
       j(A_{4u}\otimes e_1),\qquad j(A_{3u}\otimes e_1).
\]
For each choice of alternating or split quadratic groups, these
binary tensors have just one nonzero slice in the third direction.
Their padded comparison needs Polynomial Calculus degree
\(\Omega_p(n)\) and sparse size \(2^{\Omega_p(n)}\). The lower
bounds persist with field equations over each fixed finite field
of characteristic \(p\).
\end{corollary}

\begin{proof}
The first-mode ranks \(4u,3u\) differ, so even ordinary general
linear changes in the doubled format cannot identify the tensors.
For the undoubled pair, the ordinary system here agrees with the
one in \cite[Section~2 and Theorem~4.4]{RankOne}. That theorem
supplies the indicated degree and sparse-size lower bounds for the
displayed ranks, including its finite-field version.
Apply Lemma~\ref{lem:pclift}. Its substitution sends every
field variable to zero or to a single ordinary variable, which
is why it also transfers the sparse bound.
\end{proof}

In this example the comparison is decided by one rank calculation
while the equation system is expensive to refute. Both tensors
also contract to zero under the isometry groups. Thus neither
membership in this nullcone nor the existence of a short decision
procedure controls the refutation degree of these particular
equations.

\section{The definite boundary and matrix pencils}\label{sec:boundary}

A positive definite real form admits no nonzero isotropic vector.
There is a further obstruction to replacing the split forms in
Section~\ref{sec:structure} by definite forms. It affects maps much
more general than the linear inclusions used there. We measure the
obstruction by counting the pieces on which a single-object reduction
can be continuous.

The source in this section is a space of real tensors with its
Euclidean topology, possibly restricted to a subset. An orbit reduction
is a function $f$ sending each tensor to a point of a target space $Y$
with a group action, such that
\[
   T\text{ and }T'\text{ are isomorphic}
   \quad\Longleftrightarrow\quad
   f(T)\text{ and }f(T')\text{ are in the same target orbit}.
\]
Assume the quotient map $q:Y\to Y/{\sim}$ is continuous and the
orbit space is Hausdorff. This includes finite-dimensional tensor
actions of products of definite real orthogonal groups and complex
unitary groups. In these examples the orbits are compact, and the
minimum distance between orbits in the invariant Euclidean metric
defines a metric on the quotient. The quotient map to that metric
space is Lipschitz. We allow any cover of the source by subsets on
each of which $f$ is continuous in the relative topology.

\begin{theorem}\label{fm:boundary}
In format $n\times n\times 2$, $n\geq 1$, every such cover for an
ordinary tensor orbit reduction has at least
\[
                      1+\frac{n(n+1)}2
\]
members. This bound already holds on the nullcone of
$\mathrm{SL}_n\times\mathrm{SL}_n\times\mathrm{SL}_2$.
\end{theorem}

The pieces can be arbitrary subsets. In particular the bound applies to the leaves of any
branching construction whose output on each leaf is continuous in
the input restricted to that leaf. It gives no obstruction to a
general decision reduction that processes both inputs together.

\subsection{Counting pieces along a chain}

\begin{lemma}\label{fm:pieces}
Let $E_1,\ldots,E_s$ be nonempty subsets of a topological space
with $E_i\subseteq\overline{E_{i+1}}$ for $1\leq i<s$.
Suppose a function to a Hausdorff space takes a constant value
$y_i$ on each $E_i$, and these values are pairwise distinct.
Any cover by sets on which the function is continuous has at least
$s$ members.
\end{lemma}

\begin{proof}
Begin with the whole space as the open set $U_0$.
Choose $x_i\in E_i\cap U_{i-1}$ and a covering set $C_i$ containing
$x_i$. The complement of the finite set
$\{y_{i+1},\ldots,y_s\}$ is an open neighborhood of $y_i$.
Relative continuity on $C_i$ gives an open neighborhood
$U_i\subseteq U_{i-1}$ of $x_i$ such that $C_i\cap U_i$ misses
all the subsequent $E_j$. If $i<s$, the closure hypothesis implies
that $U_i$ meets $E_{i+1}$. All later chosen points belong to $U_i$
and hence avoid $C_i$. Thus the chosen sets are distinct.
\end{proof}

We apply the lemma to $qf$. We will use entire orbits for pencils
and smaller subsets of orbits when we prescribe additional data.
In particular the lemma does not require that the source contain
every tensor isomorphic to one of its elements.

\subsection{A chain of pencils under all three changes of basis}

A pencil is a pair of maps $A,B$ from a common source to a common
target. The first two mode changes give simultaneous left and right
equivalence and the third mixes $A,B$ by an invertible two by two
matrix. The degeneration orders for quiver representations and for
matrix pencils have a substantial literature, including
\cite{fmBongartz,fmPervouchine}. We give explicit real limits and
check strictness with the third mode free. We use the same limits
below with that mode fixed.

Let $N_h e_i=e_{i-1}$ on the basis $e_1,\ldots,e_h$, with $e_0=0$.
Write $J_h=(1,N_h)$ and let $J_0$ be empty. The pair $I_j$ from a
$j$-space to a $(j+1)$-space takes $e_i$ to $E_i$ and $E_{i-1}$,
respectively, for $1\leq i\leq j$, with target basis
$E_0,\ldots,E_j$. Thus $I_0$ supplies a zero row. Let $P_0$ be
one source dimension with zero target, supplying a zero column.

We construct a sequence starting at $J_n$ with a stage for each
$h=n,\ldots,1$. In the stage starting at $J_h$ there are $n-h$
additional copies of $P_0\oplus I_0$ that stay fixed. Write
$a=\lceil h/2\rceil$ and $b=\lfloor h/2\rfloor$.

\paragraph{Splitting the regular part.}
Perform $b$ steps of the form
\[
 J_l\oplus J_m \ \rightsquigarrow\ J_{l-1}\oplus J_{m+1},
 \qquad l\geq m+2,
\]
starting with $(l,m)=(h,0)$. Here the arrow denotes a limit of
equivalent pencils. In the right-hand pair keep the identity map
fixed and modify the shift by adding $t e_{l-1}$ to the image of
$f_{m+1}$, the last vector of the second chain. For $t\ne0$ this
vector has chain length $l$. The modified shift is nilpotent of
index $l$, since every other vector is killed by $l-1$ steps.
Its image contains $e_1,\ldots,e_{l-2}$ and
$f_1,\ldots,f_{m-1}$, as well as $f_m+t e_{l-1}$ when $m>0$.
These vectors form a basis of the image. When $m=0$ the new image
vector is $t e_{l-1}$ alone in addition to the first list.
The kernel dimensions are therefore two for $m>0$ and one for
$m=0$. The block sizes are $l,m$ as claimed. The limit leaves
$J_a\oplus J_b$ after the $b$ steps.

These steps are strict even with slice mixing. Remove the common
kernel of the maps and restrict the codomain to the sum of the
images. This removes precisely the fixed zero columns and rows.
Of the projective coefficient directions for the remaining pair
$(1,N)$, just the direction of $N$ gives a singular map. Divide
that map on the left by any invertible combination $u1+vN$.
Up to similarity and a nonzero scalar the result is
$(u1+vN)^{-1}N$. Its powers have the same ranks as the powers
of $N$, since the factors commute. Thus the lengths of the chains
are intrinsic, including when $N=0$.

\paragraph{Losing one unit of rank.}
Scale the first source column of $J_a$ by $t$ and let $t$ tend
to zero. With the remaining columns indexed from one, the result
is $P_0\oplus I_{a-1}$. Keep $J_b$ unchanged. The maximum rank
of a linear combination drops from $h$ to $h-1$.

\paragraph{Transferring the remaining columns.}
Starting at $j=a-1$ and $c=b$, use the steps
\begin{equation}\label{fm:pencilstep}
      I_j\oplus J_c\ \rightsquigarrow\ I_{j-1}\oplus J_{c+1}
            \qquad (j\geq 1)
\end{equation}
until $j=0$. Denote the source and target bases for $J_c$ by
$f_l,F_l$, with indices from $1$ to $c$ and nonpositive indices
interpreted as zero. In the source take the span of
$e_i+f_{c-j+1+i}$ for $1\leq i<j$. In the target take the span of
$E_i+F_{c-j+1+i}$ for $0\leq i<j$. On these spaces the two maps
give $I_{j-1}$ by direct substitution. In the quotient the column
$e_j$ maps to $E_j$ and $-F_c$, respectively. The other columns
$f_l$ keep their original maps. Thus this column extends the shift
chain by one, after a simultaneous sign change on the new basis
vectors, giving $J_{c+1}$. For $c=0$ it gives $J_1$.
Choose complements to the two indicated spans. Both matrices are
block upper triangular. Scaling the indicated subspaces at both
vertices by $t$ multiplies the off-diagonal blocks by $t$ and
leaves the diagonal blocks fixed. This proves \eqref{fm:pencilstep}.

To distinguish these pencils take the left kernel of $xA+yB$
over $\mathbb R[x,y]$. In every homogeneous degree its dimension
is unchanged under all three mode changes, since the third acts by
invertible substitution on $x,y$. Each zero row gives one free
generator of degree zero. The regular part contributes none. On
$I_j$ the equations are
\[
             xz_i+yz_{i-1}=0 \qquad (1\leq i\leq j).
\]
Coprimality of $x,y$ forces $x^j$ to divide $z_0$. The kernel is
freely generated by the vector with entries $(-y)^i x^{j-i}$
for $0\leq i\leq j$. The least degree of this additional generator
decreases at each step, until it contributes a new zero row.

The stage ends at $P_0\oplus I_0\oplus J_{h-1}$ together with the
fixed zero pairs. There were $b+1+(a-1)=h$ steps. No earlier orbit
can recur. At a fixed maximum rank the intermediate $I_j$ for
$j>0$ have one fewer common zero row than the regular pencils of
that rank, and the two kinds of pencils were distinguished internally
above. The endpoint of one stage is the starting point of the next
and is counted only once. The arguments also distinguish all the
pencils over $\mathbb C$.

\begin{proof}[Proof of Theorem~\ref{fm:boundary}]
Take the orbits in reverse order. A limit of elements of one orbit
places the entire orbit of the limit in its closure. This gives
$1+\sum_{h=1}^n h$ sets for Lemma~\ref{fm:pieces}.

To check the nullcone assertion it suffices to give determinant-one
contractions to zero. On the initial regular pair and all its
regular splits, give the slices weights $1,-1$. On each shift chain
of length $l$ give its $i$th vector weight $l+1-2i$ at both
vertices, with the source acting inversely on the right. The sum
on every chain is zero. Each identity entry has total weight one,
and each shift entry gains two from the vertex actions and loses
one from the slice action. Thus all nonzero entries go to zero
under multiplication by the corresponding powers of $t$. Once
there is a zero column, give the columns weight one except for
that column, of weight $-(n-1)$. This contracts the pencil as
well. For $n=1$ a pencil with a zero column is already zero.
Conjugating the contracting groups handles arbitrary representatives.
In particular every special-linear invariant takes its value at
zero throughout this chain.
\end{proof}

\subsection{Concise cubic tensors with a prescribed slice determinant}

One might try to circumvent the obstruction by removing all tensors
with deficient supports. We show that a quadratic lower bound survives
on a family where the full determinant polynomial of the slices is
also fixed. Here \emph{concise} means that every slot support is the
entire corresponding space.

\begin{theorem}\label{fm:concise}
Let $N=2m+r$ with positive integers $m,r$ satisfying
$r^2\geq N-2$ and $2m>r+4$. There is a family of concise real
$N\times N\times N$ tensors in the special-linear nullcone, with
a common identity slice and the same determinant polynomial in
the slice coordinates, on which any reduction as in
Theorem~\ref{fm:boundary} needs at least $1+m(m+1)/2$ continuity
pieces. In particular the lower bound can be taken to be
$N^2/8-O(N^{3/2})$ for all sufficiently large $N$.
\end{theorem}

\begin{proof}
Use the decomposition $\mathbb R^N=U\oplus W\oplus Z$ with
dimensions $m,m,r$. Choose $N-2$ distinct matrix units
$F_1,\dots,F_{N-2}$ on $Z$ and extend them by zero.
Write $X(A)$ for the matrix with sole possibly nonzero block
$A:W\to U$. Set $E=\diag(0_U,1_W,2\,1_Z)$.
Associate to a pencil $(A,B)$ the ordered slices
\[
    1_N,\quad E,\quad X(A)+F_1,\quad X(B)+F_2,\quad
    F_3,\ldots,F_{N-2}.
\]
The identity forces both matrix supports to be full. In a linear
relation among the slices the diagonal blocks on $U,W$ force the
first two coefficients to vanish. The remaining coefficients vanish
by independence on $Z$. This gives conciseness. Block triangularity
gives the determinant in coordinates $x_0,\ldots,x_{N-1}$ as
\[
 x_0^m(x_0+x_1)^m
 \det\!\left((x_0+2x_1)1_Z+\sum_{i=1}^{N-2}x_{i+1}F_i\right).
\]

Use the pencil chain of side $m$, now taking each orbit under the
two matrix groups alone. Its image under this construction lies in
one tensor orbit, since $(A,B)\mapsto(PAQ^{-1},PBQ^{-1})$ is
implemented by conjugation with $\diag(P,Q,1_Z)$. The displayed
assignment of slices is continuous, so the images retain the required
closure inclusions. We must exclude identifications by changes of
slice basis.

For this purpose take stabilizer dimensions over $\mathbb C$ for
the two matrix groups acting on the slices only. An element
$(L,R)$ acts by $M\mapsto LMR^{-1}$. The first two slices force
$L=R$ and then $L=\diag(P,Q,S)$ since $E$ has three distinct
eigenvalues. The remaining equations are precisely
\[
          PA=AQ,\qquad PB=BQ,\qquad SF_i=F_i S\quad\text{for all }i.
\]
Thus the stabilizer dimension is the pencil stabilizer dimension
plus a constant independent of the pencil. Every step of the
pencil chain is a strict degeneration over $\mathbb C$ for the two
matrix groups. The limits are explicit and the distinguishing
invariants work over $\mathbb C$. The orbit dimension strictly
decreases and hence the stabilizer dimension strictly increases
by the orbit dimension theorem \cite[Proposition~1.11]{fmBrion}.
An invertible mixing of slices commutes with the two matrix groups
and leaves their stabilizer unchanged. Consequently the images of
different pencil orbits remain inequivalent even under all three
mode changes. Lemma~\ref{fm:pieces} applies to these images.

Finally, in each matrix mode give the $U,W$ coordinates weight
$-r$ and the $Z$ coordinates weight $2m$, now using the direct
tensor action on both modes. Give the first four slices weight
$N-4$ and all others weight $-4$. In each of the three modes the
weights sum to zero. Entries supported on the first two matrix
blocks have total weight $N-4-2r=2m-r-4>0$, and entries on $Z$
have weight at least $4m-4>0$. This proves the nullcone assertion.
For sufficiently large $N$ choose $r$ to be the least integer at
least $\sqrt{N-2}$ of the same parity as $N$. Then $r=O(\sqrt N)$
and the last inequality on the parameters holds.
\end{proof}

Both bounds also hold for reductions defined on the corresponding
hyperbolically padded families with symplectic isomorphism as the
source relation. Indeed, pull a cover back along the continuous
padding map and apply Theorem~\ref{fm:symplectic}. Each padded tensor
lies in the symplectic nullcone, since the lift of a scalar map
on one primal summand contracts it to zero. The padded families
have deficient ambient supports even when the original cubic
tensors are concise.

\subsection{Long chains with only simple poles}\label{sec:simplepoles}

It is useful to compare the length of a chain with the cost of its
individual degenerations. We can make this comparison using the
same tensors. Measure a step by the least possible maximum depth of
its mode maps, as in Section~\ref{sec:depth}. This number is
unchanged when either endpoint is replaced by an isomorphic tensor.
Indeed the required precomposition or postcomposition uses only
constant invertible matrices.

\begin{corollary}\label{cor:simple}
In the pencil chain of Theorem~\ref{fm:boundary} all
\(n(n+1)/2\) successive steps have minimum depth exactly one,
with the slice coordinates fixed. The same is true of the
\(m(m+1)/2\) successive steps between the concise cubic tensors
in Theorem~\ref{fm:concise}. The minimum remains one under
independent symplectic padding, even allowing a change of slice
coordinates in comparing the padded tensors.
\end{corollary}

\begin{proof}
A depth-zero witness has integral entries and integral inverse.
On reduction it would give an isomorphism. All steps are strict
for the full three-mode action, so this gives the lower bound.

For the upper bound the pencil construction uses only changes
\((P(t),Q(t))\) at the target and source of the two arrows.
We check both maps and their inverses. In a regular split, first
choose constant bases identifying the starting pencil with the
modified shift at \(t=1\). In the decomposition of chain lengths
\(l-1,m+1\), conjugate it by
\[
       \diag(tI_{l-1},I_{m+1}).
\]
The diagonal shifts are unchanged, and only the map across the
two chains picks up the factor \(t\). This is exactly the displayed
family in the regular split. For a rank loss the operation is
multiplication of one source column by \(t\), with all other
columns fixed.

For the transfer in \eqref{fm:pencilstep}, split both vector
spaces into the indicated subrepresentation and a vector-space
complement. In these bases each of the two arrows has the form
on the left below, possibly with rectangular diagonal blocks.
The same pair of maps acts on both arrows.
\[
  \begin{pmatrix}C&D\\0&E\end{pmatrix}
   \ \longmapsto\
  \begin{pmatrix}tI&0\\0&I\end{pmatrix}
  \begin{pmatrix}C&D\\0&E\end{pmatrix}
  \begin{pmatrix}t^{-1}I&0\\0&I\end{pmatrix}
  =
  \begin{pmatrix}C&tD\\0&E\end{pmatrix}.
\]
The cross term vanishes in the limit. Each nonconstant map used
here or its inverse has pole order at most one.

For the concise cubic construction use conjugation by
\(\diag(P(t),Q(t),I_r)\). Its inverse has the same bound and the
fixed slices are unchanged. In the direct tensor convention the
second matrix mode acts by the inverse transpose, which leaves
our two-sided bound unchanged. Thus all the witnesses just
constructed are valid with depth one. The block lift carries them
to symplectic witnesses of depth one. Reflection of exact
isomorphism excludes depth zero there too.
\end{proof}

\begin{example}[The first three stages]\label{ex:chain}
For \(n=3\) write \(Z=P_0\oplus I_0\) for a zero row and column.
The chain is
\[
\begin{aligned}
 J_3&\rightsquigarrow J_2\oplus J_1
     \rightsquigarrow P_0\oplus I_1\oplus J_1
     \rightsquigarrow Z\oplus J_2\\
    &\rightsquigarrow Z\oplus J_1\oplus J_1
     \rightsquigarrow Z^{\oplus2}\oplus J_1
     \rightsquigarrow Z^{\oplus3}.
\end{aligned}
\]
The first arrow changes the nilpotent partition while the maximum
rank stays three. The second lowers the maximum rank to two.
The third leaves that rank unchanged and creates a constant
left kernel vector. These three tests see different steps of
a chain in which the individual pole bounds are identical.
\end{example}

\section{Scope of the comparisons}\label{sec:scope}

The results distinguish three ways of forgetting part of a change
of basis. Restricting it to the slot supports preserves the exact
action. Passing to a saturated lattice preserves a prescribed
limit, at a cost measured on the matrix and its inverse. Passing
to the values of invariants identifies all points of the pure
padded locus with zero. The first two operations retain information
that the third loses.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.237\linewidth}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.235\linewidth}@{}}
\toprule
Comparison & What the embedding retains & Hypothesis\\
\midrule
Exact maps on supports & Simultaneous recovery on vectors and
covectors, Theorem~\ref{thm:correction} & Semilocal base\\
Transporter counts & Explicit factors for the extra choices of
halves, Theorem~\ref{tr:localcounts} & Finite local base\\
Arc witnesses & Every feasible vector of pole bounds,
Theorem~\ref{thm:depth} & Any field\\
Affine sections & The full pulled-back ideal,
Proposition~\ref{geo:section} & Algebraically closed field,
independent pure modes\\
Ideal generators & Translated equations and universal constraints,
Theorem~\ref{geo:ideal} & As above, characteristic zero\\
Refutation degree & Two-sided comparison,
Theorem~\ref{thm:pc} & Matching support data\\
\bottomrule
\end{tabularx}
\caption{The hypotheses used for six consequences of the same
embedding. The statements about images of ideals and Laurent
witnesses have different domains of application.}
\label{tab:scope}
\end{table}

Two distinctions in Table~\ref{tab:scope} delimit possible
extensions. A list with both variances admits exact Laurent
recovery, but the projection of a symplectic transformation to
the two diagonal blocks need not preserve evaluation. The proof
of the scheme section for pure tensors therefore does not give
that section for an arbitrary mixed record. In positive
characteristic the retraction on pure tensors still gives the
exact section, even though the proof that generates the entire
ideal by translates uses complete reducibility. The local
calculation at the prime two in Theorem~\ref{tr:flag} gives an
independent reason to keep track of schemes when changing the
preserved form.

Finally the comparison with definite groups involves the topology
of orbits. Corollary~\ref{cor:simple} gives a quadratic number of
successive obstructions even with only simple poles at each step.
The argument uses continuity on each piece of a single-object
map. It leaves open how far a reduction can go when it may
examine the two inputs together.

\clearpage
\phantomsection

\end{document}